\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{microtype}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}

\theoremstyle{definition}
\newtheorem{definition}{Definition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Hzz}{H^2_0(\Omega)}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\bB}{\mathcal{B}_{\mathrm{B}}}
\newcommand{\bP}{\mathcal{B}_{\mathrm{P}}}
\newcommand{\lean}[1]{\texttt{#1}}

\title{Closed-Form Upper Bounds in Every Dimension for the Ratio of the First Two Eigenvalues of the Buckling and Clamped Plate Problems}

\author{Toru Tanaka\\
\small ORCID: \href{https://orcid.org/0009-0000-1892-9641}{\nolinkurl{0009-0000-1892-9641}}}

\date{December 2026}

\begin{document}

\maketitle

\begin{abstract}
Let $n \ge 2$ and let $\Omega \subset \R^n$ be a nonempty bounded open set.
For the buckling problem $\Delta^2 u = -\Lambda\Delta u$ and the clamped plate problem $\Delta^2 u = \Gamma u$, both posed weakly in $H^2_0(\Omega)$, we prove
\[
\frac{\Lambda_2}{\Lambda_1} \le 1 + \frac{4(n+4)^2}{(n+2)\bigl(\sqrt{n(n+2)} + 2\sqrt2\bigr)^2}
\qquad\text{and}\qquad
\frac{\Gamma_2}{\Gamma_1} \le 1 + \frac{64(n+2)}{8n^2 + 12n - 1},
\]
without any regularity of the boundary, connectedness of $\Omega$, sign condition on the first eigenfunction, or simplicity of the first eigenvalue.
In the plane the buckling bound is $17/8$; in $\R^3$ the two bounds are below $1.873$ and $427/107 < 3.991$.
More generally $\Gamma_2/\Gamma_1 \le 1 + (2n+4)/Y$ for every number $Y$ that passes an exact cubic-discriminant test, which gives for instance $5.640119$ for $n = 2$ and $3.987621$ for $n = 3$.
For every $n \ge 2$ both bounds are strictly smaller than those of Hile and Yeh (1984), namely $(n^2+8n+20)/(n+2)^2$ and the root $H > 1$ of $(x-1)^3 = 512x/(n^2(n+2))$; we show that this cubic is exactly the minimum over the free parameter of the plate bound of Hile and Yeh.
For large $n$ the new bounds are $1 + 4/n - 16(\sqrt2 - 1)/n^2 + O(n^{-3})$ and $1 + 8/n + 4/n^2 + O(n^{-3})$, against $1 + 4/n + O(n^{-3})$ and $1 + 8/n + 16/n^2 + O(n^{-3})$.
Together with the counterexamples of Dai, Sun and Zhang (2026) to the conjecture that the ball maximizes the buckling ratio, the supremum of $\Lambda_2/\Lambda_1$ over smooth bounded connected domains of $\R^d$ lies strictly above the value for the ball and at most at the first bound, for every $d \ge 2$.
The proofs use the trial functions $x_i u$, the eigenvalue equation tested with $|x|^2 u$, and the positivity of the Gram matrices of $u$, $\Delta u$, $x\cdot\nabla u$ and of $\nabla u$, $xu$, $x\Delta u$; every identity comes from integration by parts in $H^2_0(\Omega)$ without boundary terms.
The algebraic half of the proofs is formalized in Lean~4 with Mathlib ($16$ theorems, no \texttt{sorry}), and the integral identities are checked in exact rational arithmetic on explicit polynomials.
\end{abstract}

\section{Introduction and main results}
\label{sec:intro}

Let $n \ge 2$, let $\Omega \subset \R^n$ be a nonempty bounded open set, and let $\Hzz$ be the closure of $C_c^\infty(\Omega)$ in the Sobolev space $H^2(\Omega)$.
All functions are real, and $\int f$ means $\int_\Omega f\,dx$.
For $f, g \in \Hzz$ put
\[
\cA(f, g) := \int \Delta f\, \Delta g, \qquad
\bB(f, g) := \int \nabla f\cdot\nabla g, \qquad
\bP(f, g) := \int f g .
\]
The \emph{buckling eigenvalues} $0 < \Lambda_1 \le \Lambda_2 \le \cdots$ and the \emph{clamped plate eigenvalues} $0 < \Gamma_1 \le \Gamma_2 \le \cdots$ of $\Omega$ are the eigenvalues of the form $\cA$ with respect to $\bB$ and to $\bP$ on $\Hzz$, counted with multiplicity (Section~\ref{sec:setting}).
A number $\lambda$ is such an eigenvalue with eigenfunction $u \in \Hzz\setminus\{0\}$ if $\cA(u, f) = \lambda\, \cB(u, f)$ for every $f \in \Hzz$, with $\cB = \bB$ or $\cB = \bP$.
For smooth $\Omega$ these are the weak forms of
\[
\Delta^2 u = -\Lambda\Delta u \quad\text{and}\quad \Delta^2 u = \Gamma u \quad\text{in } \Omega, \qquad u = \partial_\nu u = 0 \quad\text{on } \partial\Omega .
\]
The ratios $\Lambda_2/\Lambda_1$ and $\Gamma_2/\Gamma_1$ do not change under similarities of $\R^n$.
For background on these problems see~\cite{henrot2006,gazzola2010} and Ashbaugh's survey~\cite{ashbaugh1999}.

Put
\begin{equation}
\label{eq:En}
\kappa_n := \sqrt{n(n+2)} + 2\sqrt2, \qquad
E_n := \frac{4(n+4)^2}{(n+2)\kappa_n^2} = \frac{4(n+4)^2}{(n+2)\bigl(n^2 + 2n + 8 + 4\sqrt{2n(n+2)}\bigr)} .
\end{equation}
The two expressions agree because $\kappa_n^2 = n(n+2) + 8 + 4\sqrt2\sqrt{n(n+2)}$.

\begin{theorem}[Buckling]
\label{thm:buckling}
For every $n \ge 2$ and every nonempty bounded open set $\Omega \subset \R^n$,
\[
\frac{\Lambda_2(\Omega)}{\Lambda_1(\Omega)} \le 1 + E_n
= 1 + \frac{4(n+4)^2}{(n+2)\bigl(\sqrt{n(n+2)} + 2\sqrt2\bigr)^2} .
\]
In particular $\Lambda_2/\Lambda_1 \le 17/8 = 2.125$ for $n = 2$ and $\Lambda_2/\Lambda_1 < 1.873$ for $n = 3$.
\end{theorem}

\begin{definition}[Admissible numbers]
\label{def:admissible}
For a real number $n \ge 2$ put
\[
c_n := \frac{(6-n)(n+2)}{4}, \qquad p_n := 1 + \frac n2,
\]
and for $Y \in \R$
\[
q_n(Y) := \Bigl(Y - \frac{n^2}{4}\Bigr)(Y + c_n), \qquad
r_n(Y) := \Bigl(\frac{n^2}{4} - \frac n2\Bigl(Y - \frac{n^2}{4}\Bigr)\Bigr)(Y + c_n).
\]
A number $Y$ is \emph{admissible for $n$} if $n^2/4 < Y < n(n+2)/4$ and, with $p = p_n$, $q = q_n(Y)$, $r = r_n(Y)$,
\begin{equation}
\label{eq:test}
4\,(p^2 + 3q)^3 < (27 r + 9 p q + 2 p^3)^2 .
\end{equation}
\end{definition}

For rational $n$ and $Y$ this is a finite test in exact rational arithmetic.

\begin{theorem}[Clamped plate]
\label{thm:plate}
Let $n \ge 2$ and let $\Omega \subset \R^n$ be a nonempty bounded open set.
\begin{enumerate}
\item[(a)] For every number $Y$ that is admissible for $n$,
\[
\frac{\Gamma_2(\Omega)}{\Gamma_1(\Omega)} \le 1 + \frac{2n+4}{Y} .
\]
\item[(b)] The number $Y_n := (8n^2 + 12n - 1)/32$ is admissible for $n$. Hence
\[
\frac{\Gamma_2(\Omega)}{\Gamma_1(\Omega)} \le 1 + \frac{64(n+2)}{8n^2 + 12n - 1} .
\]
\end{enumerate}
In particular $\Gamma_2/\Gamma_1 \le 311/55 < 5.6546$ for $n = 2$ and $\Gamma_2/\Gamma_1 \le 427/107 < 3.991$ for $n = 3$.
The numbers $Y = 1.724094$ for $n = 2$ and $Y = 3.347145$ for $n = 3$ are admissible, and with them part~(a) gives the sharper bounds $\Gamma_2/\Gamma_1 \le 5.640119$ and $\Gamma_2/\Gamma_1 \le 3.987621$ (Table~\ref{tab:bestY}).
\end{theorem}

Hile and Yeh~\cite{hileyeh1984} proved, for domains with sufficiently smooth boundary, $\Lambda_2/\Lambda_1 \le (n^2 + 8n + 20)/(n+2)^2$ and a bound on $\Gamma_2/\Gamma_1$ that depends on a free parameter $\sigma > 0$.
In Ashbaugh's survey~\cite[(3.68), (3.69)]{ashbaugh1999} the plate bound is stated as the root larger than $1$ of a cubic; Proposition~\ref{prop:hileyeh} below shows that this root is exactly the least value of the bound of Hile and Yeh over $\sigma$.

\begin{theorem}[Strict improvement over Hile and Yeh]
\label{thm:compare}
Let $n \ge 2$.
\begin{enumerate}
\item[(a)] $1 + E_n < (n^2 + 8n + 20)/(n+2)^2$. More precisely, for every real $n > 0$ the inequality $E_n < 4(n+4)/(n+2)^2$ holds if and only if $n < \sqrt{2n(n+2)}$, and this holds for every $n > 0$.
\item[(b)] The equation $(x - 1)^3 = 512x/(n^2(n+2))$ has exactly one root $H_n > 1$, and
\[
1 + \frac{64(n+2)}{8n^2 + 12n - 1} < H_n .
\]
The number $H_n$ is the least value over $\sigma > 0$ of the plate bound of Hile and Yeh~\cite[Theorem~3]{hileyeh1984} (Proposition~\ref{prop:hileyeh}).
\item[(c)] As $n \to \infty$,
\begin{align*}
1 + E_n &= 1 + \frac 4n - \frac{16(\sqrt2 - 1)}{n^2} + O(n^{-3}), \\
\frac{n^2 + 8n + 20}{(n+2)^2} &= 1 + \frac 4n + O(n^{-3}), \\
1 + \frac{64(n+2)}{8n^2 + 12n - 1} &= 1 + \frac 8n + \frac{4}{n^2} + O(n^{-3}), \\
H_n &= 1 + \frac 8n + \frac{16}{n^2} + O(n^{-3}).
\end{align*}
\end{enumerate}
\end{theorem}

Parts (a) and (b) are statements about real numbers; they hold for every real $n \ge 2$.
Since every admissible $Y$ used in Table~\ref{tab:bestY} is at least $Y_n$, the bounds of Theorem~\ref{thm:plate}(a) listed there are also below $H_n$.

\begin{remark}[Assumptions]
\label{rem:assumptions}
(a) No regularity of $\partial\Omega$ and no connectedness of $\Omega$ is assumed; Hile and Yeh state their bounds for bounded domains with sufficiently smooth boundary~\cite[Theorem~6]{hileyeh1984}.
(b) The proofs use one first eigenfunction $u$ and nothing about it beyond $u \in \Hzz$ and the weak eigenvalue equation: $u$ may change sign, and the first eigenvalue may be multiple (then the bounds hold trivially, since the ratio is $1$).
(c) The constants are closed formulas, and every step of the proofs can be checked by hand; the exact expansions of two polynomials (Lemma~\ref{lem:rational} and Theorem~\ref{thm:compare}(b)) are given in full.
\end{remark}

\subsection*{Context}

Payne, P\'olya and Weinberger~\cite{payne1956} proved $\Lambda_2/\Lambda_1 < 1 + 4/n$, and their method gives $\Gamma_2/\Gamma_1 \le (1 + 4/n)^2$; Hile and Yeh~\cite{hileyeh1984} improved both constants (Table~\ref{tab:main}).
We read these statements in Ashbaugh's survey~\cite[(3.61)--(3.64), (3.68), (3.69)]{ashbaugh1999} (equation numbers of the arXiv version \texttt{math/0008087v1}), and the statements of Hile and Yeh also in their paper (Section~\ref{sec:prior}).
Ashbaugh~\cite{ashbaugh1999} asked whether the ball maximizes both ratios.
In November 2026, Dai, Sun and Zhang showed that it does not, in every dimension $d \ge 2$, with smooth bounded connected domains that have small holes~\cite{dai2026buckling,dai2026plate}.
For the buckling problem they denote by $S_d$ the supremum of $\Lambda_2/\Lambda_1$ over smooth bounded connected domains of $\R^d$ and by $C_d$ its value for the ball, and state in Remark~6.1(i) of~\cite{dai2026buckling}
\[
C_d < S_d \le \frac{d^2 + 8d + 20}{(d+2)^2}, \qquad\text{``What is the exact value of } S_d\text{?''}
\]
Theorems~\ref{thm:buckling}--\ref{thm:compare} lower the upper end in every dimension.

\begin{corollary}
\label{cor:sup}
Let $d \ge 2$.
Let $S_d$ and $P_d$ be the suprema of $\Lambda_2/\Lambda_1$ and of $\Gamma_2/\Gamma_1$ over all bounded connected open sets $\Omega \subset \R^d$ with smooth boundary, and let $C_d$ and $\rho_d$ be the values of these ratios for the ball. Then
\[
C_d < S_d \le 1 + E_d < \frac{d^2 + 8d + 20}{(d+2)^2}
\qquad\text{and}\qquad
\rho_d < P_d \le 1 + \frac{64(d+2)}{8d^2 + 12d - 1} < H_d .
\]
The same upper bounds hold for the suprema over all nonempty bounded open sets.
\end{corollary}

\begin{proof}
The inequalities $C_d < S_d$ and $\rho_d < P_d$ are the main results of~\cite{dai2026buckling} and~\cite{dai2026plate}.
The other inequalities are Theorems~\ref{thm:buckling}, \ref{thm:plate} and~\ref{thm:compare}.
\end{proof}

The exact values of $S_d$ and $P_d$ remain open.
In the plane, the companion manuscript~\cite{tanaka2026planar} proves the stronger bounds $\Lambda_2/\Lambda_1 \le 1.982$ and $\Gamma_2/\Gamma_1 \le 5.002$ with one more trial function, $(x_1^2 + x_2^2 - \kappa)u$, and exact rational certificates found by a computer search; the bounds of the present paper are closed formulas in every dimension with a proof by hand.

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{4pt}
\caption{Upper bounds for $\Lambda_2/\Lambda_1$ (buckling) and $\Gamma_2/\Gamma_1$ (clamped plate) in $\R^n$, rounded up to six decimals. ``Hile--Yeh'' is $(n^2+8n+20)/(n+2)^2$ for the buckling problem and the root $H_n$ of Theorem~\ref{thm:compare}(b) for the plate. ``Thm.~\ref{thm:plate}(a)'' uses the admissible $Y$ of Table~\ref{tab:bestY}. The columns ``ball'' are floating-point values of the ratios for the unit ball, rounded to six decimals; they are not proved statements (Section~\ref{sec:float}). The ball does not maximize either ratio~\cite{dai2026buckling,dai2026plate}.}
\label{tab:main}
\begin{tabular}{@{}rlllllll@{}}
\toprule
& \multicolumn{3}{c}{Buckling $\Lambda_2/\Lambda_1$} & \multicolumn{4}{c}{Clamped plate $\Gamma_2/\Gamma_1$} \\
\cmidrule(lr){2-4}\cmidrule(l){5-8}
$n$ & Hile--Yeh & Thm.~\ref{thm:buckling} & ball & Hile--Yeh & Thm.~\ref{thm:plate}(b) & Thm.~\ref{thm:plate}(a) & ball \\
\midrule
2 & 2.500000 & 2.125000 & 1.796395 & 7.102749 & 5.654546 & 5.640119 & 4.331076 \\
3 & 2.120000 & 1.872879 & 1.645184 & 4.791879 & 3.990655 & 3.987621 & 3.238937 \\
4 & 1.888889 & 1.714532 & 1.543396 & 3.703040 & 3.194286 & 3.193045 & 2.691140 \\
5 & 1.734694 & 1.605308 & 1.470046 & 3.081222 & 2.729730 & 2.728949 & 2.361369 \\
6 & 1.625000 & 1.525256 & 1.414590 & 2.683402 & 2.426184 & 2.425583 & 2.140783 \\
7 & 1.543210 & 1.464002 & 1.371138 & 2.408913 & 2.212632 & 2.212132 & 1.982698 \\
8 & 1.480000 & 1.415596 & 1.336141 & 2.209008 & 2.054366 & 2.053936 & 1.863751 \\
9 & 1.429753 & 1.376364 & 1.307328 & 2.057394 & 1.932451 & 1.932075 & 1.770946 \\
10 & 1.388889 & 1.343919 & 1.283177 & 1.938717 & 1.835691 & 1.835360 & 1.696478 \\
100 & 1.039985 & 1.039350 & & 1.081579 & 1.080396 & 1.080388 & \\
1000 & 1.004000 & 1.003994 & & 1.008016 & 1.008004 & 1.008004 & \\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Overview of the argument}

Both proofs follow one pattern.
After a translation, a first eigenfunction $u$ is normalized by $\cB(u, u) = 1$ and $\cB(x_i u, u) = 0$ for $i = 1, \ldots, n$, so that the $n$ trial functions $x_i u$ are orthogonal to $u$; the Rayleigh--Ritz inequality for them, summed over $i$, bounds $\lambda_2$ by a quotient of integrals of $u$ (step~2).
Testing the eigenvalue equation with $|x|^2 u$ eliminates the weighted integral $\int |x|^2(\Delta u)^2$ (step~3).
What remains is controlled by the positivity of Gram matrices: of the scalar functions $u$, $\Delta u$, $x\cdot\nabla u$, and for the plate also of the vector fields $\nabla u$, $xu$, $x\Delta u$ (step~4).
All entries of these matrices are computed from integration by parts identities that hold for every function of $\Hzz$ without boundary terms (Section~\ref{sec:ibp}).
The final step is algebra on finitely many real numbers (step~5): for the buckling problem an exact square identity, for the plate a reduction to the positivity of a cubic on $[0, \infty)$, which Lemma~\ref{lem:cubic} decides by a discriminant test.
This algebraic half is formalized in Lean~4 (Section~\ref{sec:verification}).

The trial functions $x_i u$ are those of Payne, P\'olya and Weinberger and of Hile and Yeh~\cite{payne1956,hileyeh1984}.
The gain comes from the Gram matrix inequalities of step~4, which tie the integrals of $u$ together more tightly than the Cauchy--Schwarz estimates of the classical arguments.
Section~\ref{sec:float} reports floating-point evidence that, for $n = 2, \ldots, 5$, a much larger relaxation built on the same trial functions gives the same values.

\paragraph{Organization.}
Section~\ref{sec:setting} sets up the variational problem and proves the two spectral facts (E1) and (E2) that the proofs use.
Section~\ref{sec:ibp} proves the integration by parts identities.
Section~\ref{sec:algebra} proves two algebraic lemmas.
Sections~\ref{sec:proof-buckling} and~\ref{sec:proof-plate} prove Theorems~\ref{thm:buckling} and~\ref{thm:plate}, and Section~\ref{sec:compare} proves Theorem~\ref{thm:compare} and Proposition~\ref{prop:hileyeh}.
Section~\ref{sec:verification} describes the Lean formalization and the exact checks, Section~\ref{sec:float} the floating-point context, Section~\ref{sec:prior} prior work, and Section~\ref{sec:repro} reproducibility.

\section{The variational setting}
\label{sec:setting}

Throughout, $\Omega \subset \R^n$ is a nonempty bounded open set, $V := \Hzz$, $\|\cdot\|$ is the norm of $L^2(\Omega)$, $\|\nabla f\|^2 := \sum_j \|\partial_j f\|^2$, and $d > 0$ and $\alpha \in \R$ are such that $\Omega \subset (\alpha, \alpha + d) \times \R^{n-1}$.
The norm of $H^2(\Omega)$ is $\|f\|_{H^2}^2 := \|f\|^2 + \|\nabla f\|^2 + \sum_{j,k}\|\partial_j\partial_k f\|^2$.

\begin{proposition}[The form $\cA$]
\label{prop:norm}
For every $f \in V$:
\begin{enumerate}
\item[(a)] $\|f\| \le d\,\|\nabla f\|$;
\item[(b)] $\|\nabla f\|^2 = -\int f\Delta f$, hence $\|\nabla f\| \le d\,\|\Delta f\|$;
\item[(c)] $\sum_{j,k}\|\partial_j\partial_k f\|^2 = \|\Delta f\|^2 = \cA(f, f)$.
\end{enumerate}
Consequently $\|f\|_{H^2}^2 \le (1 + d^2 + d^4)\, \cA(f, f) \le n(1 + d^2 + d^4)\|f\|_{H^2}^2$, and $(V, \cA)$ is a Hilbert space.
\end{proposition}

\begin{proof}
Let first $f \in C_c^\infty(\Omega)$, extended by zero to $\R^n$, and write $x = (x_1, x')$.
(a) $f(x) = \int_\alpha^{x_1} \partial_1 f(t, x')\, dt$, so $|f(x)|^2 \le d\int_\alpha^{\alpha + d}|\partial_1 f(t, x')|^2\, dt$ by the Cauchy--Schwarz inequality; integrating over $x_1 \in (\alpha, \alpha + d)$ and $x' \in \R^{n-1}$ gives $\|f\|^2 \le d^2\|\partial_1 f\|^2 \le d^2\|\nabla f\|^2$.
(b) $\partial_j(f\,\partial_j f) = (\partial_j f)^2 + f\,\partial_j^2 f$ integrates to zero, which gives the identity; then $\|\nabla f\|^2 \le \|f\|\,\|\Delta f\| \le d\,\|\nabla f\|\,\|\Delta f\|$ by~(a).
(c) Integrating by parts twice, $\int \partial_j^2 f\,\partial_k^2 f = -\int \partial_j f\,\partial_j\partial_k^2 f = \int (\partial_j\partial_k f)^2$; sum over $j$ and $k$.
All terms in (a)--(c) are continuous on $H^2(\Omega)$, so (a)--(c) hold on $V$ by density.
The first inequality of the last statement follows from (a)--(c), the second from $(\Delta f)^2 \le n\sum_j (\partial_j^2 f)^2$.
So the norm of $\cA$ is equivalent on $V$ to the norm of $H^2(\Omega)$, in which $V$ is closed.
\end{proof}

\begin{proposition}[Compactness]
\label{prop:compact}
Every bounded sequence in $(V, \cA)$ has a subsequence that converges in $H^1(\Omega)$.
\end{proposition}

\begin{proof}
Let $B$ be an open ball with $\Omega \subset B$.
Extension by zero maps $C_c^\infty(\Omega)$ into $C_c^\infty(B)$ and preserves all Sobolev norms, so it extends to an isometry $Z: H^2_0(\Omega) \to H^2_0(B)$, and $\partial_k(Zf) = Z(\partial_k f) \in H^1_0(B)$ for $k = 1, \ldots, n$.
Let $(f_m)$ be bounded in $(V, \cA)$; by Proposition~\ref{prop:norm} the sequences $Zf_m$ and $\partial_k Zf_m$ are bounded in $H^1_0(B)$.
By the Rellich--Kondrachov theorem on the ball $B$ (see~\cite[Chapter~9]{brezis2011} or~\cite[Chapter~7]{gilbarg2001}) the embedding $H^1_0(B) \hookrightarrow L^2(B)$ is compact, so after passing to a subsequence $n + 1$ times all these sequences converge in $L^2(B)$.
Then $(f_m)$ converges in $H^1(\Omega)$.
\end{proof}

\begin{proposition}[Spectral decomposition]
\label{prop:spectral}
Let $\cB \in \{\bB, \bP\}$.
There are $0 < \lambda_1 \le \lambda_2 \le \cdots$ with $\lambda_k \to \infty$ and $e_1, e_2, \ldots \in V$ such that
\[
\cB(e_j, e_k) = \delta_{jk}, \qquad \cA(e_k, f) = \lambda_k\, \cB(e_k, f) \quad\text{for all } f \in V,
\]
and such that for every $w \in V$, with $c_k := \cB(w, e_k)$,
\begin{equation}
\label{eq:expansion}
\cA(w, w) = \sum_k \lambda_k c_k^2, \qquad \cB(w, w) = \sum_k c_k^2 .
\end{equation}
Every eigenvalue of $\cA$ with respect to $\cB$ is one of the $\lambda_k$, and it occurs in the sequence as often as the dimension of its eigenspace.
If $u$ is any eigenfunction for $\lambda_1$, the $e_k$ can be chosen with $e_1 = u/\cB(u, u)^{1/2}$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:norm}, $|\cB(f, g)| \le C\, \cA(f, f)^{1/2} \cA(g, g)^{1/2}$ with $C = d^2$ for $\bB$ and $C = d^4$ for $\bP$, and $\cB(f, f) > 0$ for $f \ne 0$.
By the Riesz representation theorem there is a bounded operator $K$ on $(V, \cA)$ with $\cA(Kf, g) = \cB(f, g)$ for all $f, g$.
It is self-adjoint because $\cB$ is symmetric, positive because $\cA(Kf, f) = \cB(f, f) \ge 0$, and injective because $Kf = 0$ forces $\cB(f, f) = 0$.
It is compact: if $(f_m)$ is bounded in $V$, Proposition~\ref{prop:compact} gives a subsequence with $\cB(f_m - f_l, f_m - f_l) \to 0$, and by the Cauchy--Schwarz inequality for $\cB$
\[
\cA\bigl(K(f_m - f_l), K(f_m - f_l)\bigr)^{1/2} = \sup_{\cA(g, g) \le 1} \cB(f_m - f_l, g) \le C^{1/2}\, \cB(f_m - f_l, f_m - f_l)^{1/2} .
\]
The space $V$ is separable (as a subspace of $H^2(\Omega)$) and infinite-dimensional (it contains infinitely many nonzero functions with disjoint supports).
By the spectral theorem for compact self-adjoint operators~\cite[Theorem~6.11]{brezis2011}, $V$ has an $\cA$-orthonormal basis $(\varphi_k)$ of eigenvectors, $K\varphi_k = \mu_k\varphi_k$; here $\mu_k > 0$, each eigenspace is finite-dimensional, $\mu_k \to 0$, and within each eigenspace the orthonormal basis may be chosen freely.
Order the $\mu_k$ decreasingly and put $\lambda_k := 1/\mu_k$ and $e_k := \lambda_k^{1/2}\varphi_k$.
The equation $\cA(u, g) = \lambda\cB(u, g)$ for all $g$ is equivalent to $u = \lambda Ku$, which gives the correspondence of eigenvalues and eigenspaces and $\cA(e_k, g) = \lambda_k\cB(e_k, g)$; then $\cB(e_j, e_k) = \lambda_j^{-1}\cA(e_j, e_k) = \delta_{jk}$.
For $w \in V$ we have $\cA(w, \varphi_k)\varphi_k = \lambda_k^{-1}\cA(w, e_k)e_k = \cB(w, e_k)e_k$, so the expansion of $w$ in the basis $(\varphi_k)$ is $\sum_k c_k e_k$, and Parseval's identity gives $\cA(w, w) = \sum_k\cA(w, \varphi_k)^2 = \sum_k\lambda_k c_k^2$.
Since $\cB$ is continuous on $V$ and $\cB(\sum_{k \le N} c_k e_k, \sum_{k \le N} c_k e_k) = \sum_{k \le N} c_k^2$, also $\cB(w, w) = \sum_k c_k^2$.
Finally, choosing the $\cA$-orthonormal basis of the eigenspace of $\lambda_1$ to start with $u/\cA(u, u)^{1/2}$ gives $e_1 = u/\cB(u, u)^{1/2}$, because $\cA(u, u) = \lambda_1\cB(u, u)$.
\end{proof}

We write $\Lambda_k := \lambda_k$ for $\cB = \bB$ and $\Gamma_k := \lambda_k$ for $\cB = \bP$.
By~\eqref{eq:expansion}, $\lambda_k$ is the min--max value $\min_E\max_{w \in E\setminus\{0\}}\cA(w, w)/\cB(w, w)$ over $k$-dimensional subspaces $E \subset V$, so these are the usual eigenvalues.
The proofs use only the following two consequences.

\begin{corollary}[The facts (E1) and (E2)]
\label{cor:E}
Let $\cB \in \{\bB, \bP\}$.
\begin{enumerate}
\item[(E1)] There is $u \in V\setminus\{0\}$ with $\cA(u, f) = \lambda_1\,\cB(u, f)$ for every $f \in V$.
\item[(E2)] If $u$ is as in (E1), then $\cA(w, w) \ge \lambda_2\,\cB(w, w)$ for every $w \in V$ with $\cB(w, u) = 0$.
\end{enumerate}
\end{corollary}

\begin{proof}
(E1) Take $u = e_1$.
(E2) Choose the $e_k$ with $e_1 = u/\cB(u, u)^{1/2}$ (Proposition~\ref{prop:spectral}). Then $c_1 = 0$, and $\cA(w, w) = \sum_{k \ge 2}\lambda_k c_k^2 \ge \lambda_2\sum_{k \ge 2}c_k^2 = \lambda_2\cB(w, w)$ by~\eqref{eq:expansion}.
\end{proof}

\begin{remark}[Translations]
\label{rem:translation}
For $z_0 \in \R^n$ the map $f \mapsto f(\cdot - z_0)$ sends $C_c^\infty(\Omega)$ onto $C_c^\infty(\Omega + z_0)$ and preserves the norms of $H^2$ and the three forms.
Hence it maps $H^2_0(\Omega)$ onto $H^2_0(\Omega + z_0)$, the eigenvalues of $\Omega$ and $\Omega + z_0$ coincide, and $u$ is an eigenfunction for $\lambda_1(\Omega)$ if and only if $u(\cdot - z_0)$ is one for $\lambda_1(\Omega + z_0)$.
\end{remark}

\begin{remark}
\label{rem:nothing-else}
Corollary~\ref{cor:E} holds for every eigenfunction of $\lambda_1$, also when $\lambda_1$ is multiple, in which case $\lambda_2 = \lambda_1$.
Nothing else is used about $\Omega$ or $u$ in the proofs of Theorems~\ref{thm:buckling} and~\ref{thm:plate}: the boundary of $\Omega$ may be irregular, $\Omega$ may be disconnected, and $u$ may change sign.
For fourth-order problems such properties are delicate; see~\cite{gazzola2010}.
\end{remark}

\section{Integration by parts without boundary terms}
\label{sec:ibp}

In this section $x$ denotes the position vector in $\R^n$, $e_1, \ldots, e_n$ the standard basis, and all integrals are finite because $\Omega$ is bounded and the functions involved are in $H^2(\Omega)$.

\begin{lemma}[Integration by parts]
\label{lem:ibp}
Let $v \in \Hzz$, let $P$ be a polynomial, let $k \in \{1, \ldots, n\}$, and let each of $F$ and $G$ be $v$ or a first partial derivative of $v$. Then
\[
\int (\partial_k P)\, F G + \int P\, (\partial_k F)\, G + \int P\, F\, (\partial_k G) = 0 .
\]
\end{lemma}

\begin{proof}
Let first $v \in C_c^\infty(\Omega)$.
The integrand is $\partial_k(PFG)$, and $PFG$ is smooth with compact support in $\Omega$.
Extend it by zero to $\R^n$ and integrate first in the variable $x_k$; the result is zero.
Now let $v \in \Hzz$ be arbitrary, and let $\varphi_j \in C_c^\infty(\Omega)$ converge to $v$ in $H^2(\Omega)$.
Each of the three integrals has the form $\int Q\, X Y$, where $Q \in \{P, \partial_k P\}$ is bounded on $\Omega$, say by $M$, and $X$, $Y$ are partial derivatives of $v$ of order at most $2$.
Write $X_j$, $Y_j$ for the same derivatives of $\varphi_j$.
By the Cauchy--Schwarz inequality,
\[
\Bigl|\int Q\,(XY - X_jY_j)\Bigr| \le M\bigl(\|X - X_j\|\,\|Y\| + \|X_j\|\,\|Y - Y_j\|\bigr) \le M\,\|v - \varphi_j\|_{H^2}\bigl(\|v\|_{H^2} + \|\varphi_j\|_{H^2}\bigr),
\]
which tends to $0$. So the identity passes to the limit.
\end{proof}

No boundary term appears, and the proof uses no regularity of $\partial\Omega$.

\begin{lemma}[Products with polynomials]
\label{lem:products}
If $v \in \Hzz$ and $P$ is a polynomial, then $Pv \in \Hzz$, and its weak derivatives of order at most $2$ are given by the product rule. In particular, for $i = 1, \ldots, n$,
\begin{align*}
\nabla(x_i v) &= v\, e_i + x_i \nabla v, & \Delta(x_i v) &= x_i\, \Delta v + 2\,\partial_i v, \\
\nabla(|x|^2 v) &= 2v\, x + |x|^2 \nabla v, & \Delta(|x|^2 v) &= |x|^2 \Delta v + 4\, x\cdot\nabla v + 2n\, v .
\end{align*}
\end{lemma}

\begin{proof}
Let $\varphi_j \in C_c^\infty(\Omega)$ converge to $v$ in $H^2(\Omega)$.
Then $P\varphi_j \in C_c^\infty(\Omega)$, and its derivatives of order at most $2$ are given by the product rule.
Since $P$ and its derivatives are bounded on $\Omega$, these derivatives converge in $L^2(\Omega)$ to the expressions that the product rule gives for $Pv$.
Hence $(P\varphi_j)$ is a Cauchy sequence in $H^2(\Omega)$; its limit lies in the closed subspace $\Hzz$, it equals $Pv$ (the limit in $L^2$), and its weak derivatives are the limits of the derivatives of $P\varphi_j$.
The four formulas are the product rule with $\Delta x_i = 0$, $\Delta|x|^2 = 2n$ and $\nabla|x|^2 = 2x$.
\end{proof}

\begin{lemma}[Four identities]
\label{lem:identities}
For every $v \in \Hzz$:
\begin{enumerate}
\item[(I1)] $\int v\,\Delta v = -\int |\nabla v|^2$;
\item[(I2)] $\int v\,(x\cdot\nabla v) = -\frac n2 \int v^2$, and $\int v\,\partial_i v = 0$ for every $i$;
\item[(I3)] $\int \Delta v\,(x\cdot\nabla v) = \frac{n-2}{2}\int |\nabla v|^2$;
\item[(I4)] $\int |x|^2 v\,\Delta v = n\int v^2 - \int |x|^2|\nabla v|^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
Each identity is a sum of cases of Lemma~\ref{lem:ibp}.

(I1) Take $P = 1$, $F = v$, $G = \partial_k v$ and the index $k$: $\int (\partial_k v)^2 + \int v\,\partial_k^2 v = 0$. Sum over $k$.

(I2) Take $P = x_k$, $F = G = v$ and the index $k$: $\int v^2 + 2\int x_k v\,\partial_k v = 0$. Sum over $k$. With $P = 1$, $F = G = v$ and the index $i$: $2\int v\,\partial_i v = 0$.

(I3) Take $P = x_j$, $F = \partial_k v$, $G = \partial_j v$ and the index $k$:
\[
\int \delta_{jk}\,\partial_k v\,\partial_j v + \int x_j\,\partial_k^2 v\,\partial_j v + \int x_j\,\partial_k v\,\partial_j\partial_k v = 0 .
\]
Summing over $j$ and $k$ gives $\int |\nabla v|^2 + \int \Delta v\,(x\cdot\nabla v) + N = 0$ with $N := \sum_{j,k}\int x_j\,\partial_k v\,\partial_j\partial_k v$.
Next take $P = x_j$, $F = G = \partial_k v$ and the index $j$: $\int (\partial_k v)^2 + 2\int x_j\,\partial_k v\,\partial_j\partial_k v = 0$. Summing over $j$ and $k$ gives $n\int|\nabla v|^2 + 2N = 0$.
Eliminating $N$ gives $\int \Delta v\,(x\cdot\nabla v) = (\frac n2 - 1)\int|\nabla v|^2$.

(I4) Take $P = |x|^2$, $F = v$, $G = \partial_k v$ and the index $k$: $2\int x_k v\,\partial_k v + \int |x|^2(\partial_k v)^2 + \int |x|^2 v\,\partial_k^2 v = 0$. Sum over $k$ and use (I2).
\end{proof}

\begin{lemma}[The trial functions]
\label{lem:trial}
For every $u \in \Hzz$, with $W := \int |x|^2 (\Delta u)^2$:
\begin{enumerate}
\item[(T1)] $\sum_i \int |\nabla(x_i u)|^2 = \int |x|^2|\nabla u|^2$;
\item[(T2)] $\sum_i \int (\Delta(x_i u))^2 = W + 2n\int |\nabla u|^2$;
\item[(T3)] $\int \Delta u\,\Delta(|x|^2 u) = W - 4\int |\nabla u|^2$;
\item[(T4)] $\int \nabla u\cdot\nabla(|x|^2 u) = \int |x|^2|\nabla u|^2 - n\int u^2$;
\item[(T5)] $\int \nabla(x_i u)\cdot\nabla u = \int x_i |\nabla u|^2$ for every $i$.
\end{enumerate}
\end{lemma}

\begin{proof}
Insert the formulas of Lemma~\ref{lem:products} and use Lemma~\ref{lem:identities}.
\begin{enumerate}
\item[(T1)] $\sum_i |u\, e_i + x_i\nabla u|^2 = n u^2 + 2u\,(x\cdot\nabla u) + |x|^2|\nabla u|^2$, and $\int 2u\,(x\cdot\nabla u) = -n\int u^2$ by (I2).
\item[(T2)] $\sum_i (x_i\Delta u + 2\partial_i u)^2 = |x|^2(\Delta u)^2 + 4\Delta u\,(x\cdot\nabla u) + 4|\nabla u|^2$, and by (I3) the integral of the last two terms is $(2(n-2) + 4)\int|\nabla u|^2 = 2n\int|\nabla u|^2$.
\item[(T3)] $\Delta u\,(|x|^2\Delta u + 4x\cdot\nabla u + 2nu)$, and by (I3) and (I1) the integral of the last two terms is $(2(n-2) - 2n)\int|\nabla u|^2 = -4\int|\nabla u|^2$.
\item[(T4)] $\nabla u\cdot(2u\,x + |x|^2\nabla u) = 2u\,(x\cdot\nabla u) + |x|^2|\nabla u|^2$, and (I2).
\item[(T5)] $(u\,e_i + x_i\nabla u)\cdot\nabla u = u\,\partial_i u + x_i|\nabla u|^2$, and (I2).
\end{enumerate}
\end{proof}

\begin{remark}[Where the clamped condition enters]
\label{rem:hinged}
Identity (I3), and with it (T2), (T3) and the forms~\eqref{eq:gramB}, \eqref{eq:gramS}, \eqref{eq:gramV} below, use that the first derivatives of $v$ also vanish at the boundary in the sense of $\Hzz$.
They fail in general for functions of $H^2(\Omega)\cap H^1_0(\Omega)$; Section~\ref{sec:verification} records an exact check of this on an explicit function.
\end{remark}

\section{Two algebraic lemmas}
\label{sec:algebra}

\begin{lemma}[A cubic]
\label{lem:cubic}
Let $p, q, r > 0$ with $4(p^2 + 3q)^3 < (27r + 9pq + 2p^3)^2$.
Then $s^3 + ps^2 - qs + r > 0$ for every $s \ge 0$.
\end{lemma}

\begin{proof}
Put $\delta := \sqrt{p^2 + 3q}$ and $t := (\delta - p)/3$.
Then $\delta > p$, $t > 0$ and $3t^2 + 2pt = (\delta^2 - p^2)/3 = q$, and expanding with $\delta^2 = p^2 + 3q$ gives
\[
s^3 + ps^2 - qs + r = (s - t)^2(s + p + 2t) + \frac{27r + 9pq + 2p^3 - 2\delta^3}{27} .
\]
The first term is nonnegative for $s \ge 0$.
The second is positive, because $2\delta^3$ and $27r + 9pq + 2p^3$ are positive and $(2\delta^3)^2 = 4(p^2 + 3q)^3 < (27r + 9pq + 2p^3)^2$.
\end{proof}

\begin{remark}[The test is exact]
\label{rem:exact}
If $p, q, r > 0$ and $4(p^2 + 3q)^3 \ge (27r + 9pq + 2p^3)^2$, the same identity shows that the cubic is not positive at $s = t > 0$.
So for numbers $Y$ in $(n^2/4, n(n+2)/4)$, the condition~\eqref{eq:test} is exactly the condition under which the cubic in step~5(d) of the proof of Theorem~\ref{thm:plate} is positive for all $s > 0$; the argument cannot certify a number $Y$ that fails it.
\end{remark}

\begin{lemma}[The rational constant]
\label{lem:rational}
For every real $n \ge 2$ the number $Y_n = (8n^2 + 12n - 1)/32$ is admissible for $n$.
\end{lemma}

\begin{proof}
First, $Y_n - n^2/4 = (12n - 1)/32 > 0$ and $n(n+2)/4 - Y_n = (4n + 1)/32 > 0$.
Next, $Y_n + c_n = (44n + 95)/32$, so with $p = p_n$, $q = q_n(Y_n)$ and $r = r_n(Y_n)$,
\[
p = \frac{n+2}{2}, \qquad
q = \frac{(12n - 1)(44n + 95)}{2^{10}}, \qquad
r = \frac{n(4n + 1)(44n + 95)}{2^{11}},
\]
and
\begin{align*}
27r + 9pq + 2p^3 &= \frac{X}{2^{10}}, & X &:= 5008n^3 + 16944n^2 + 13791n + 1193, \\
p^2 + 3q &= \frac{Z}{2^{10}}, & Z &:= 1840n^2 + 4312n + 739 .
\end{align*}
Hence $2^{28}\bigl((27r + 9pq + 2p^3)^2 - 4(p^2 + 3q)^3\bigr) = 256X^2 - Z^3$, and expanding,
\begin{gather*}
256X^2 - Z^3 = 27\,(44n + 95)\, Q(n), \qquad\text{where} \\
Q(n) := 160768n^5 - 641792n^4 + 306304n^3 + 5522336n^2 + 536964n - 15295 .
\end{gather*}
With $a := n - 2 \ge 0$,
\[
Q(2 + a) = 160768a^5 + 965888a^4 + 1602688a^3 + 4818592a^2 + 18626052a + 20474313 > 0,
\]
and multiplying out,
\begin{multline*}
256X^2 - Z^3 = 190992384a^6 + 1941829632a^5 + 6676445952a^4 + 13643368704a^3 \\
+ 45936412848a^2 + 116354806776a + 101163580533 > 0 .
\end{multline*}
So~\eqref{eq:test} holds.
\end{proof}

The number $Y_n$ is not the best admissible number.
With the admissible numbers of Table~\ref{tab:bestY} the bound is smaller than that of Theorem~\ref{thm:plate}(b) by $0.01442$ for $n = 2$, by $0.00303$ for $n = 3$ and by $0.00033$ for $n = 10$ (differences truncated after five decimals).

\begin{table}[t]
\centering
\small
\caption{Admissible numbers for Theorem~\ref{thm:plate}(a). For each $n$, the number $Y$ has six decimals, $Y$ is admissible for $n$, and $Y + 10^{-6}$ is not; both facts are decided exactly in rational arithmetic by \nolinkurl{verify_bounds.py} and were rechecked independently for this manuscript. The last column is $1 + (2n+4)/Y$ rounded up to six decimals. The column $Y_n$ gives the constant of Lemma~\ref{lem:rational}.}
\label{tab:bestY}
\begin{tabular}{@{}rrrl@{}}
\toprule
$n$ & $Y_n = (8n^2 + 12n - 1)/32$ & admissible $Y$ & $1 + (2n+4)/Y$ \\
\midrule
2 & $55/32 = 1.71875$ & 1.724094 & 5.640119 \\
3 & $107/32 = 3.34375$ & 3.347145 & 3.987621 \\
4 & $175/32 = 5.46875$ & 5.471846 & 3.193045 \\
5 & $259/32 = 8.09375$ & 8.097408 & 2.728949 \\
6 & $359/32 = 11.21875$ & 11.223479 & 2.425583 \\
7 & $475/32 = 14.84375$ & 14.849875 & 2.212132 \\
8 & $607/32 = 18.96875$ & 18.976490 & 2.053936 \\
9 & $755/32 = 23.59375$ & 23.603263 & 1.932075 \\
10 & $919/32 = 28.71875$ & 28.730150 & 1.835360 \\
100 & $81199/32 = 2537.46875$ & 2537.693589 & 1.080388 \\
1000 & $8011999/32 = 250374.96875$ & 250377.377101 & 1.008004 \\
\bottomrule
\end{tabular}
\end{table}

\section{Proof of Theorem~\ref{thm:buckling}}
\label{sec:proof-buckling}

\paragraph{Step 1: normalization.}
Let $u$ be as in (E1) for $\cB = \bB$, and write $\Lambda := \Lambda_1$.
Since $\bB$ is positive definite on $V$, $\int|\nabla u|^2 > 0$; multiply $u$ by a constant so that $\int|\nabla u|^2 = 1$.
Replace $\Omega$ by $\Omega - z_0$ and $u$ by $u(\cdot + z_0)$, where $z_0 := \int x\,|\nabla u|^2$; by Remark~\ref{rem:translation} this changes neither the eigenvalues nor (E1), and afterwards $\int x_i|\nabla u|^2 = 0$ for $i = 1, \ldots, n$.
By (E1) with $f = u$, $\Lambda = \cA(u, u) = \int(\Delta u)^2$, and $\Lambda > 0$.
Put
\[
m := \int u^2, \qquad R := \int (x\cdot\nabla u)^2, \qquad D := \int |x|^2|\nabla u|^2, \qquad W := \int |x|^2(\Delta u)^2 .
\]
Then $D > 0$, because $\nabla u$ does not vanish almost everywhere, and $R \le D$, because $(x\cdot\nabla u)^2 \le |x|^2|\nabla u|^2$ at every point.

\paragraph{Step 2: Rayleigh--Ritz.}
By Lemma~\ref{lem:products} the functions $x_i u$ lie in $V$, and by (T5) and step~1, $\bB(x_i u, u) = \int x_i|\nabla u|^2 = 0$.
By (E2), $\Lambda_2\,\bB(x_i u, x_i u) \le \cA(x_i u, x_i u)$ for each $i$.
Summing over $i$ and using (T1) and (T2) gives $\Lambda_2 D \le W + 2n$.

\paragraph{Step 3: the equation.}
Apply (E1) with $f = |x|^2 u \in V$: $\cA(u, |x|^2 u) = \Lambda\,\bB(u, |x|^2 u)$.
By (T3) and (T4) this reads $W - 4 = \Lambda(D - nm)$.
Together with step~2,
\begin{equation}
\label{eq:ritzB}
\Lambda_2 D \le \Lambda D - n\Lambda m + 2n + 4 .
\end{equation}

\paragraph{Step 4: positivity.}
For all real $\xi, \eta, \zeta$, the function $\xi u + \eta\Delta u + \zeta\, x\cdot\nabla u$ lies in $L^2(\Omega)$, and by (I1), (I2), (I3) and $\int|\nabla u|^2 = 1$,
\begin{equation}
\label{eq:gramB}
0 \le \int (\xi u + \eta\Delta u + \zeta\, x\cdot\nabla u)^2 = m\xi^2 + \Lambda\eta^2 + R\zeta^2 - 2\xi\eta - nm\,\xi\zeta + (n-2)\,\eta\zeta =: \Phi(\xi, \eta, \zeta) .
\end{equation}
The mixed terms are $2\xi\eta\int u\Delta u$, $2\xi\zeta\int u\,(x\cdot\nabla u)$ and $2\eta\zeta\int\Delta u\,(x\cdot\nabla u)$.

\paragraph{Step 5: algebra.}
The rest uses only~\eqref{eq:ritzB}, \eqref{eq:gramB}, $R \le D$, $\Lambda > 0$ and $D > 0$.

(a) $\Phi(\Lambda, 1, 0) = \Lambda(\Lambda m - 1)$, so $\Lambda m \ge 1$.
If $\Lambda m = 1$, then with $\tau := R + 1$ (note $R = \Phi(0, 0, 1) \ge 0$) a direct computation gives $\Phi(\Lambda\tau, \tau, 1) = R - 2\tau = -R - 2 < 0$, a contradiction.
Hence
\[
\mu := \Lambda m - 1 > 0 .
\]

(b) $\Phi\bigl(\tfrac12\Lambda nm - \tfrac12(n-2),\, m,\, \mu\bigr) = \mu\bigl(\mu\,(R - n^2m/4) - m\bigr)$, so $R \ge n^2m/4 + m/\mu$.

(c) Hence, using $\Lambda m = 1 + \mu$,
\[
\Lambda D \ge \Lambda R \ge \Lambda m\Bigl(\frac{n^2}{4} + \frac1\mu\Bigr) = \frac{(1 + \mu)(4 + n^2\mu)}{4\mu} .
\]

(d) Since $n\Lambda m = n + n\mu$, inequality~\eqref{eq:ritzB} reads $(\Lambda_2 - \Lambda)D \le n + 4 - n\mu$.

(e) For every real $\mu$,
\begin{equation}
\label{eq:square}
(n+4)^2(1 + \mu)(4 + n^2\mu) - (n+2)\kappa_n^2\,\mu\,(n + 4 - n\mu)
= \Bigl(\bigl(2n + (n+2)\sqrt{2n(n+2)}\bigr)\mu - 2(n+4)\Bigr)^2 \ge 0 .
\end{equation}
To verify~\eqref{eq:square}, write $\rho := \sqrt{n(n+2)}$ and $w := \sqrt2$, so that $\kappa_n = \rho + 2w$ and $\sqrt{2n(n+2)} = w\rho$, expand both sides as polynomials in $\mu$, $\rho$ and $w$, and reduce with $\rho^2 = n(n+2)$ and $w^2 = 2$.
With~(c), $(n+2)\kappa_n^2\,\mu\,(n + 4 - n\mu) \le (n+4)^2\cdot 4\mu\cdot\Lambda D$.
Dividing by $(n+2)\kappa_n^2\,\mu > 0$ gives $n + 4 - n\mu \le E_n\,\Lambda D$.

(f) By (d) and (e), $(\Lambda_2 - \Lambda)D \le E_n\Lambda D$. Since $D > 0$, $\Lambda_2 \le (1 + E_n)\Lambda$.
\qed

\paragraph{The values for $n = 2$ and $n = 3$.}
For $n = 2$, $\kappa_2 = \sqrt8 + 2\sqrt2 = 4\sqrt2$, so $E_2 = 4\cdot 36/(4\cdot 32) = 9/8$ and the bound is $17/8$.
For $n = 3$, $E_3 = 196/(115 + 20\sqrt{30})$, and $E_3 < 873/1000$ is equivalent to $\sqrt{30} > 95605/17460$, which holds because $95605^2 = 9140316025 < 9145548000 = 30\cdot 17460^2$; so $1 + E_3 < 1.873$.
Numerically $1 + E_3 = 1.87287815\ldots$.

\begin{remark}[Equality in the square identity]
\label{rem:tight-buckling}
Equality in~\eqref{eq:square} holds for $\mu = 2(n+4)/\bigl(2n + (n+2)\sqrt{2n(n+2)}\bigr)$, which is $3/5$ for $n = 2$.
The seeded search of Section~\ref{sec:float} finds numbers that satisfy~\eqref{eq:ritzB}, \eqref{eq:gramB} and $R \le D$ and reach $1 + E_n$ in floating point for $n = 2, 3, 5$; this suggests that step~5 loses nothing, but we have not proved it.
\end{remark}

\section{Proof of Theorem~\ref{thm:plate}}
\label{sec:proof-plate}

\paragraph{Step 1: normalization.}
Let $u$ be as in (E1) for $\cB = \bP$, and write $\Gamma := \Gamma_1$.
Multiply $u$ by a constant so that $\int u^2 = 1$, and translate as in Section~\ref{sec:proof-buckling} (now with $z_0 := \int x\,u^2$) so that $\int x_i u^2 = 0$ for $i = 1, \ldots, n$.
By (E1) with $f = u$, $\Gamma = \int(\Delta u)^2 > 0$.
Put
\[
g := \int|\nabla u|^2, \quad S := \int|x|^2u^2, \quad R := \int(x\cdot\nabla u)^2, \quad T := \int|x|^2|\nabla u|^2, \quad W := \int|x|^2(\Delta u)^2 .
\]
Then $g \ge 1/d^2 > 0$ by Proposition~\ref{prop:norm}(a), $S > 0$ because $u$ does not vanish almost everywhere, and $R \le T$.
Put $c_n := (6-n)(n+2)/4$ as in Definition~\ref{def:admissible}, and note $n^2/4 + c_n = n + 3$.

\paragraph{Step 2: Rayleigh--Ritz.}
The functions $x_i u$ lie in $V$ and $\bP(x_i u, u) = \int x_i u^2 = 0$.
By (E2), $\Gamma_2\int x_i^2u^2 \le \cA(x_i u, x_i u)$. Summing over $i$ and using (T2) gives $\Gamma_2 S \le W + 2ng$.

\paragraph{Step 3: the equation.}
By (E1) with $f = |x|^2u$ and by (T3), $W - 4g = \cA(u, |x|^2u) = \Gamma\int|x|^2u^2 = \Gamma S$.
Together with step~2,
\begin{equation}
\label{eq:ritzP}
\Gamma_2 S \le \Gamma S + (2n + 4)\,g .
\end{equation}

\paragraph{Step 4: positivity.}
For all real $\xi, \eta, \zeta$, by (I1)--(I4), $\int u^2 = 1$ and $W = \Gamma S + 4g$,
\begin{align}
\label{eq:gramS}
0 &\le \int (\xi u + \eta\Delta u + \zeta\, x\cdot\nabla u)^2 = \xi^2 + \Gamma\eta^2 + R\zeta^2 - 2g\,\xi\eta - n\,\xi\zeta + (n-2)g\,\eta\zeta =: \Psi(\xi, \eta, \zeta), \\
\label{eq:gramV}
0 &\le \int |\xi\nabla u + \eta\, u\, x + \zeta\,\Delta u\, x|^2 \notag \\
&= g\xi^2 + S\eta^2 + (\Gamma S + 4g)\zeta^2 - n\,\xi\eta + (n-2)g\,\xi\zeta + 2(n - T)\,\eta\zeta =: \chi(\xi, \eta, \zeta) .
\end{align}
In~\eqref{eq:gramV} the mixed terms are $2\xi\eta\int u\,(x\cdot\nabla u)$, $2\xi\zeta\int\Delta u\,(x\cdot\nabla u)$ and $2\eta\zeta\int|x|^2u\,\Delta u$, evaluated by (I2), (I3) and (I4).

\paragraph{Step 5: algebra.}
The rest uses only~\eqref{eq:ritzP}, \eqref{eq:gramS}, \eqref{eq:gramV}, $R \le T$, $g > 0$ and $S > 0$.

(a) $\Psi(g, 1, 0) = \Gamma - g^2$, so $\Gamma \ge g^2$.
If $\Gamma = g^2$, then $\Psi\bigl(g(R+1), R+1, g\bigr) = (\Gamma - g^2)(R+1)^2 - g^2(R+2) = -g^2(R+2) < 0$ (note $R = \Psi(0,0,1) \ge 0$), a contradiction.
So $\delta := \Gamma - g^2 > 0$.
Next, $\Psi\bigl(\tfrac12\Gamma n - \tfrac12(n-2)g^2,\, g,\, \delta\bigr) = \delta\bigl((R - n^2/4)\delta - g^2\bigr)$, so with $\theta := g^2/\delta > 0$,
\begin{equation}
\label{eq:Tlow}
T \ge R \ge \frac{n^2}{4} + \theta .
\end{equation}

(b) For all real $\beta, \gamma$,
\[
\chi\bigl(n\beta - (n-2)g\gamma,\, 2g\beta,\, 2g\gamma\bigr)
= g(4gS - n^2)\beta^2 + 8g^2\Bigl(\frac{n(n+2)}{4} - T\Bigr)\beta\gamma + 4g^2(\Gamma S + c_n g)\gamma^2 \ge 0 .
\]
A real quadratic form $A\beta^2 + 2B\beta\gamma + C\gamma^2$ that is nonnegative for all real $\beta, \gamma$ has $A \ge 0$, $C \ge 0$ and $B^2 \le AC$: the first two follow at $(1, 0)$ and $(0, 1)$; if $A > 0$, the value $A(AC - B^2)$ at $(B, -A)$ is nonnegative; if $A = 0$, nonnegativity of $2B\beta + C$ for all $\beta$ forces $B = 0$.
Applied here, after division by $16g^3 > 0$ in the last case, this gives
\begin{equation}
\label{eq:vecfacts}
4gS \ge n^2, \qquad \Gamma S + c_n g \ge 0, \qquad g\Bigl(T - \frac{n(n+2)}{4}\Bigr)^2 \le \Bigl(gS - \frac{n^2}{4}\Bigr)(\Gamma S + c_n g) .
\end{equation}

(c) Put $y := \Gamma S/g > 0$.
Since $\Gamma = g^2 + \delta = g^2(1 + \theta)/\theta$, we have $gS(1 + \theta) = \theta y$.
Multiplying the three facts of~\eqref{eq:vecfacts} by $1 + \theta$, by $1/g$ and by $(1 + \theta)/g$ respectively gives
\begin{equation}
\label{eq:ythree}
n^2(1 + \theta) \le 4\theta y, \qquad y + c_n \ge 0, \qquad
\Bigl(T - \frac{n(n+2)}{4}\Bigr)^2(1 + \theta) \le \Bigl(\theta y - \frac{n^2(1 + \theta)}{4}\Bigr)(y + c_n) .
\end{equation}

(d) \emph{The test.}
Let $Y$ be admissible for $n$, and put $p := p_n$, $q := q_n(Y)$, $r := r_n(Y)$.
Since $Y + c_n > n^2/4 + c_n = n + 3 > 0$ and $n^2/4 - (n/2)(Y - n^2/4) > n^2/4 - (n/2)(n/2) = 0$, the numbers $p, q, r$ are positive.
We claim $y \ge Y$. Suppose $y < Y$.

If $\theta \le n/2$, the first inequality of~\eqref{eq:ythree} gives $y \ge n^2/4 + n^2/(4\theta) \ge n^2/4 + n/2 = n(n+2)/4 > Y$, a contradiction.

If $\theta > n/2$, put $s := \theta - n/2 > 0$.
By~\eqref{eq:Tlow}, $T - n(n+2)/4 \ge \theta - n/2 = s > 0$, so $(T - n(n+2)/4)^2 \ge s^2$.
By~\eqref{eq:ythree}, the two factors $U(y) := \theta y - n^2(1 + \theta)/4$ and $V(y) := y + c_n$ are nonnegative, and both are nondecreasing in $y$; since $y < Y$, $0 \le U(y) \le U(Y)$ and $0 \le V(y) \le V(Y)$.
Hence
\[
s^2(1 + \theta) \le U(y)V(y) \le \Bigl(\theta Y - \frac{n^2(1 + \theta)}{4}\Bigr)(Y + c_n) .
\]
With $\theta = n/2 + s$ and $1 + \theta = p + s$, the difference of the two ends is
\[
s^2(p + s) - \Bigl(s\Bigl(Y - \frac{n^2}{4}\Bigr) + \frac n2\Bigl(Y - \frac{n^2}{4}\Bigr) - \frac{n^2}{4}\Bigr)(Y + c_n) = s^3 + ps^2 - qs + r .
\]
So this cubic is not positive at $s > 0$, which contradicts Lemma~\ref{lem:cubic}. Hence $y \ge Y$.

(e) By~\eqref{eq:ritzP}, $\Gamma_2/\Gamma \le 1 + (2n+4)g/(\Gamma S) = 1 + (2n+4)/y \le 1 + (2n+4)/Y$.
This proves part~(a).

(f) By Lemma~\ref{lem:rational}, $Y_n$ is admissible, and $(2n+4)/Y_n = 64(n+2)/(8n^2 + 12n - 1)$.
This proves part~(b).
\qed

\paragraph{The values for $n = 2$ and $n = 3$.}
Part~(b) gives $1 + 256/55 = 311/55$ for $n = 2$ and $1 + 320/107 = 427/107 = 3.99065\ldots$ for $n = 3$.
The numbers $Y$ of Table~\ref{tab:bestY} are admissible by an exact evaluation of~\eqref{eq:test}, and $1 + 8/1.724094 = 5.6401182\ldots$ and $1 + 10/3.347145 = 3.9876207\ldots$.

\section{Comparison with Hile and Yeh}
\label{sec:compare}

\subsection{The plate bound of Hile and Yeh is the cubic}

Theorem~3 of Hile and Yeh~\cite[p.~124]{hileyeh1984} bounds the ratio of consecutive eigenvalues of the clamped plate in $\R^m$; we read it as: for every $\sigma > 0$, the ratio is at most $1 + \sigma + q(\sigma)M(m)$, with
\[
q(\sigma) = \Bigl(\frac{(1 + \sigma)^3}{\sigma}\Bigr)^{1/2}, \qquad
M(m) = \frac{32}{3}\Bigl(\frac23\Bigr)^{1/2} m^{-1}(m + 2)^{-1/2} .
\]
On page~127 they note that ``a closed form expression for the optimal $\sigma$ is difficult to attain, since one is required to solve a cubic equation'', and on page~128 they print the resulting values $H_2 \doteq 7.103$, $H_3 \doteq 4.792$, \ldots, $H_{1000} \doteq 1.008015963$.
Ashbaugh's survey~\cite[(3.69)]{ashbaugh1999} states the bound as the root larger than $1$ of $(x - 1)^3 = 512x/(n^2(n+2))$ ``(though Hile and Yeh formulated their result in rather different terms)''.
The following proposition (our arithmetic) shows that the two formulations agree exactly.

\begin{proposition}
\label{prop:hileyeh}
Let $n > 0$, $K := M(n)$ and $F(\sigma) := 1 + \sigma + K\bigl((1 + \sigma)^3/\sigma\bigr)^{1/2}$ for $\sigma > 0$.
There is a unique $\sigma^* \in (0, 1/2)$ such that $F$ is strictly decreasing on $(0, \sigma^*]$ and strictly increasing on $[\sigma^*, \infty)$, and
\[
\min_{\sigma > 0} F(\sigma) = F(\sigma^*) = H_n,
\]
the unique root larger than $1$ of $(x - 1)^3 = 512x/(n^2(n+2))$.
\end{proposition}

\begin{proof}
Put $c := 512/(n^2(n+2))$.
Then $K^2 = \frac{1024}{9}\cdot\frac23\cdot\frac{1}{n^2(n+2)} = \frac{4c}{27}$.
Differentiating,
\[
F'(\sigma) = 1 + \frac K2(1 + \sigma)^{1/2}\sigma^{-3/2}\bigl(3\sigma - (1 + \sigma)\bigr) = 1 - \frac K2(1 + \sigma)^{1/2}\sigma^{-3/2}(1 - 2\sigma) .
\]
For $\sigma \ge 1/2$ the subtracted term is not positive, so $F'(\sigma) \ge 1$.
For $0 < \sigma < 1/2$ both $K(1 + \sigma)^{1/2}(1 - 2\sigma)$ and $2\sigma^{3/2}$ are positive, so, squaring and using $K^2 = 4c/27$,
\[
F'(\sigma) < 0 \iff K(1 + \sigma)^{1/2}(1 - 2\sigma) > 2\sigma^{3/2} \iff \phi(\sigma) > 0, \qquad \phi(\sigma) := c(1 + \sigma)(1 - 2\sigma)^2 - 27\sigma^3,
\]
and likewise $F'(\sigma) = 0 \iff \phi(\sigma) = 0$.
On $(0, 1/2)$, $\phi'(\sigma) = -3c(1 - 2\sigma)(1 + 2\sigma) - 81\sigma^2 < 0$, $\phi(0) = c > 0$ and $\phi(1/2) = -27/8 < 0$.
So $\phi$ has exactly one zero $\sigma^* \in (0, 1/2)$, $F' < 0$ on $(0, \sigma^*)$ and $F' > 0$ on $(\sigma^*, \infty)$, which proves the monotonicity and $\min F = F(\sigma^*)$.

At $\sigma = \sigma^*$ we have $K(1 + \sigma)^{1/2} = 2\sigma^{3/2}/(1 - 2\sigma)$, hence
\[
K\Bigl(\frac{(1 + \sigma)^3}{\sigma}\Bigr)^{1/2} = K(1 + \sigma)^{1/2}\cdot\frac{1 + \sigma}{\sigma^{1/2}} = \frac{2\sigma(1 + \sigma)}{1 - 2\sigma},
\qquad
F(\sigma^*) = 1 + \sigma + \frac{2\sigma(1 + \sigma)}{1 - 2\sigma} = \frac{1 + \sigma}{1 - 2\sigma} =: x .
\]
Then $x > 1$, $x - 1 = 3\sigma/(1 - 2\sigma)$, and
\[
\frac{(x - 1)^3}{x} = \frac{27\sigma^3}{(1 - 2\sigma)^2(1 + \sigma)} = c
\]
because $\phi(\sigma^*) = 0$.
So $x$ is a root larger than $1$ of $(x - 1)^3 = cx$, and $x = H_n$ by the uniqueness proved in Section~\ref{sec:proof-compare}.
\end{proof}

The values printed by Hile and Yeh agree with $H_n$ up to $0.001$; the largest difference among the printed values is at $n = 8$, where $H_8 = 2.2090077\ldots$ and the printed value is $2.210$.
The printed values are not all upper bounds of $H_n$: for $n = 5$, $H_5 = 3.081221\ldots$ and the printed value is $3.081$; for $n = 1000$, $H_{1000} = 1.0080159786\ldots$ and the printed value is $1.008015963$.
Theorem~\ref{thm:compare} compares with $H_n$; the bound of Theorem~\ref{thm:plate}(b) is also below each printed value (checked exactly for the eleven printed dimensions).

\subsection{Proof of Theorem~\ref{thm:compare}}
\label{sec:proof-compare}

(a) We have $(n^2 + 8n + 20)/(n+2)^2 = 1 + 4(n+4)/(n+2)^2$.
For $n > 0$, $E_n < 4(n+4)/(n+2)^2$ is equivalent to $(n+4)(n+2) < \kappa_n^2 = n^2 + 2n + 8 + 4\sqrt{2n(n+2)}$, that is, to $n < \sqrt{2n(n+2)}$, which holds because $n^2 < 2n^2 + 4n$.

(b) Let $f(x) := (x - 1)^3 n^2(n + 2) - 512x$.
Then $f(1) = -512 < 0$, $f'(x) = 3(x - 1)^2n^2(n+2) - 512$ is strictly increasing on $[1, \infty)$ with $f'(1) < 0$, and $f(x) \to \infty$.
So $f$ is strictly decreasing and negative on $[1, x_c]$, where $x_c > 1$ is the zero of $f'$, and strictly increasing on $[x_c, \infty)$.
Hence $f$ has exactly one zero $H_n > 1$, the root of $(x - 1)^3 = 512x/(n^2(n+2))$, and a number $x > 1$ satisfies $x < H_n$ if and only if $f(x) < 0$.

Let $L_n := 8n^2 + 12n - 1 > 0$ and $x := 1 + 64(n+2)/L_n$.
Multiplying $f(x) < 0$ by $L_n^3/512$, the inequality $x < H_n$ is equivalent to
\[
512\,n^2(n+2)^4 < L_n^2\bigl(L_n + 64(n+2)\bigr) = L_n^2(8n^2 + 76n + 127) .
\]
With $a := n - 2 \ge 0$,
\begin{multline*}
L_n^2\bigl(L_n + 64(n+2)\bigr) - 512\,n^2(n+2)^4 \\
= 2304a^5 + 34496a^4 + 201344a^3 + 570728a^2 + 783364a + 416487 > 0 .
\end{multline*}
In the variable $n$ this difference is $2304n^5 + 11456n^4 + 17536n^3 + 6248n^2 - 2972n + 127$.
The last statement of~(b) is Proposition~\ref{prop:hileyeh}.

(c) Write $\epsilon := 1/n$.
Since $\sqrt{2n(n+2)} = \sqrt2\, n(1 + 2\epsilon)^{1/2} = \sqrt2\,(n + 1 + O(\epsilon))$, we have $\kappa_n^2 = n^2\bigl(1 + (2 + 4\sqrt2)\epsilon + O(\epsilon^2)\bigr)$, and
\begin{align*}
E_n &= \frac{4\epsilon\,(1 + 4\epsilon)^2}{(1 + 2\epsilon)\bigl(1 + (2 + 4\sqrt2)\epsilon + O(\epsilon^2)\bigr)} \\
&= 4\epsilon\bigl(1 + (8 - 2 - 2 - 4\sqrt2)\epsilon + O(\epsilon^2)\bigr) = 4\epsilon - 16(\sqrt2 - 1)\epsilon^2 + O(\epsilon^3) .
\end{align*}
Next, $4(n+4)/(n+2)^2 = 4\epsilon(1 + 4\epsilon)(1 + 2\epsilon)^{-2} = 4\epsilon(1 + 4\epsilon)(1 - 4\epsilon + O(\epsilon^2)) = 4\epsilon + O(\epsilon^3)$, and
\[
\frac{64(n+2)}{8n^2 + 12n - 1} = \frac{8\epsilon(1 + 2\epsilon)}{1 + \frac32\epsilon - \frac18\epsilon^2} = 8\epsilon\Bigl(1 + \frac12\epsilon + O(\epsilon^2)\Bigr) = 8\epsilon + 4\epsilon^2 + O(\epsilon^3) .
\]
Finally let $t := H_n - 1 > 0$, so that $t^3 = c(1 + t)$ with $c = 512/(n^2(n+2)) = 512\epsilon^3(1 + 2\epsilon)^{-1}$.
If $t \ge 1$, then $1 + t \le 2t$ gives $t^3 \le 2ct \le 2ct^3$, so $2c \ge 1$, which is false for $n \ge 10$; so $t < 1$ for $n \ge 10$, then $t^3 < 2c$ and $t = O(\epsilon)$.
Hence $t = c^{1/3}(1 + t)^{1/3} = 8\epsilon(1 + O(\epsilon))$, and then $(1 + t)^{1/3} = 1 + \frac83\epsilon + O(\epsilon^2)$ and $c^{1/3} = 8\epsilon(1 - \frac23\epsilon + O(\epsilon^2))$, so
\[
t = 8\epsilon\Bigl(1 - \frac23\epsilon + \frac83\epsilon + O(\epsilon^2)\Bigr) = 8\epsilon + 16\epsilon^2 + O(\epsilon^3) .
\]
\qed

The rows $n = 100$ and $n = 1000$ of Table~\ref{tab:main} agree with these expansions: in both rows each of the four remainders, multiplied by $n^3$, has absolute value below $25$.

\section{Verification and formalization}
\label{sec:verification}

\subsection{Scope}

Each proof has an analytic half and an algebraic half.
The analytic half consists of Propositions~\ref{prop:norm}--\ref{prop:spectral}, Corollary~\ref{cor:E}, Lemmas~\ref{lem:ibp}--\ref{lem:trial}, and steps~1--4 of Sections~\ref{sec:proof-buckling} and~\ref{sec:proof-plate}.
It produces finitely many real numbers ($\Lambda, \Lambda_2, m, R, D$ for the buckling problem; $\Gamma, \Gamma_2, g, S, R, T$ for the plate) together with the relations~\eqref{eq:ritzB}, \eqref{eq:gramB}, $R \le D$, and~\eqref{eq:ritzP}, \eqref{eq:gramS}, \eqref{eq:gramV}, $R \le T$.
The algebraic half (step~5 of both proofs, Lemmas~\ref{lem:cubic} and~\ref{lem:rational}, Theorem~\ref{thm:compare}(a),(b) and the values for $n = 2, 3$) derives the bounds from these relations alone.

\emph{The Lean formalization covers the entire algebraic half and nothing of the analytic half.}
It does not formalize Sobolev spaces, weak derivatives, eigenvalues or the spectral theorem.
Its main theorems take the integrals as real numbers, and their hypotheses are exactly the relations listed above, coefficient by coefficient; that these relations hold for a first eigenfunction is the content of steps~1--4, which are proved by hand in this paper and checked, as identities between integrals, on explicit functions by two programs (Section~\ref{sec:python}).

\subsection{The Lean formalization}
\label{sec:lean}

The file \nolinkurl{TruthMines/BucklingPlateRatio/AllDimensions.lean} of the repository (Section~\ref{sec:repro}) is written for Lean~4 (\texttt{v4.35.0}) and Mathlib~\cite{lean4,mathlib2020}, with \texttt{autoImplicit} set to \texttt{false}; the file \nolinkurl{lake-manifest.json} of the repository pins Mathlib at revision
\begin{center}
\texttt{56a005855ea17e0b0958f73ec801ae140b0a1679}.
\end{center}
It contains two definitions, \lean{bucklingExcess} ($= E_n$) and \lean{PlateTest} (the condition~\eqref{eq:test}), and $16$ theorems, listed in Table~\ref{tab:map}.
It contains no \texttt{sorry}.
For this manuscript the file was built from a fresh copy of the pinned commit on a separate machine with \texttt{lake build} \nolinkurl{TruthMines.BucklingPlateRatio.AllDimensions} (build completed; the only warning is a Lake note that suggests the module system for the import of \texttt{Mathlib.Tactic.Ring}), and the repository's auditor \texttt{tools/verify\_lean.py -{}-compiled}, which reads declarations and transitive axioms from Lean's kernel environment, reported all $16$ theorems with the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} only, no disallowed axioms and no errors.

The Lean theorems are stated for real $n$: \lean{buckling\_ratio\_bound} assumes $n > 0$ and the plate theorems assume $n \ge 2$; this only makes the statements more general.
The theorem \lean{plateBound\_lt\_hileYeh} is stated for every $H > 1$ that solves the cubic; existence and uniqueness of that root is part~(b) of the proof of Theorem~\ref{thm:compare} and is not in Lean.
Proposition~\ref{prop:hileyeh} and the asymptotics of Theorem~\ref{thm:compare}(c) are not formalized.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{3pt}
\caption{What checks what. ``By hand'' means the proof in this paper. The Lean theorems are in namespace \texttt{TruthMines.BucklingPlateRatio}. ``Exact'' Python checks use rational arithmetic only.}
\label{tab:map}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.29\textwidth}>{\raggedright\arraybackslash}p{0.33\textwidth}>{\raggedright\arraybackslash}p{0.33\textwidth}@{}}
\toprule
Proof component & Lean~4 theorem & Python check \\
\midrule
Props.~\ref{prop:norm}--\ref{prop:spectral}, Cor.~\ref{cor:E} (E1), (E2), Lemmas~\ref{lem:ibp}, \ref{lem:products} & not formalized & none \\
Lemmas~\ref{lem:identities}, \ref{lem:trial}; forms~\eqref{eq:gramB}, \eqref{eq:gramS}, \eqref{eq:gramV} & not formalized & both sides computed exactly on explicit polynomials: \nolinkurl{verify_bounds.py} ($n = 2$--$5$), \nolinkurl{independent_check.py} ($n = 2$--$4$) \\
Thm.~\ref{thm:buckling}, step 5(a)--(f) & \lean{buckling\_ratio\_bound} & forms at the given points, Gram determinant \\
Square identity~\eqref{eq:square} & \lean{buckling\_square\_identity} & exact, modulo $\rho^2 = n(n+2)$, $w^2 = 2$ \\
Second form of $E_n$; $E_2 = 9/8$ & \lean{bucklingExcess\_eq}, \lean{bucklingExcess\_two} & exact \\
Thm.~\ref{thm:plate}, step 5(a) & \lean{plate\_scalar\_gram} & forms at the given points \\
Thm.~\ref{thm:plate}, step 5(b); quadratic forms in two variables & \lean{plate\_vector\_gram}, \lean{quadratic\_form\_nonneg} & form at the given point \\
Thm.~\ref{thm:plate}, steps 5(c)--(e); part (a) & \lean{plate\_algebra}, \lean{plate\_ratio\_bound\_of\_disc} & the cubic in $s$ \\
Lemma~\ref{lem:cubic} & \lean{cubic\_pos} & the identity, modulo $\delta^2 = p^2 + 3q$ \\
Lemma~\ref{lem:rational}; Thm.~\ref{thm:plate}(b) & \lean{plateTest\_rational}, \lean{plate\_ratio\_bound} & positive coefficients in $a = n - 2$ \\
Thm.~\ref{thm:compare}(a) & \lean{bucklingExcess\_lt\_hileYeh} & exact, per dimension \\
Thm.~\ref{thm:compare}(b), comparison & \lean{plateBound\_lt\_hileYeh} (for every root $H > 1$) & positive coefficients; per dimension \\
$n = 3$: $1 + E_3 < 1.873$; $427/107 < 3.991$ & \lean{bucklingExcess\_three\_lt}, \lean{plateBound\_three} & table \\
Admissible $Y$ of Table~\ref{tab:bestY} & \lean{plate\_ratio\_bound\_of\_disc} applies; \lean{PlateTest} not instantiated & exact test for $Y$ and $Y + 10^{-6}$ \\
Thm.~\ref{thm:compare}(b) uniqueness, (c); Prop.~\ref{prop:hileyeh} & not formalized & floating point (grid minimum of $F$; rows $n = 100, 1000$) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{The exact Python checks}
\label{sec:python}

Two programs that use only the Python standard library check the algebra and, on explicit functions, the integral identities.

\nolinkurl{verify_bounds.py} (with \nolinkurl{ratio_bounds.py}, \nolinkurl{integral_identities.py}, \nolinkurl{product_functions.py} and \nolinkurl{polynomials.py}) checks $15$ polynomial identities of the algebraic half (the forms at the points used in step~5, the Gram determinant, the square identity~\eqref{eq:square}, the cubic in $s$, and the identity of Lemma~\ref{lem:cubic}); four facts for every $n \ge 2$ (the two differences of Lemma~\ref{lem:rational} as identities, and the admissibility of $Y_n$ and the comparison of Theorem~\ref{thm:compare}(b) by the positivity of all coefficients in $a = n - 2$); and every number of Tables~\ref{tab:main} and~\ref{tab:bestY} except the columns ``ball'' and $Y_n$, by exact enclosures and exact tests.
It also computes, for $n = 2, 3, 4, 5$, both sides of (I1)--(I4), (T1)--(T5), $\int u\,\partial_i u = 0$, and of the forms~\eqref{eq:gramB}/\eqref{eq:gramS} and~\eqref{eq:gramV} at three points, for an explicit function $u$ on the cube $(-1, 1)^n$: a sum of two products $\prod_i (1 - x_i^2)^2(\alpha_i + \beta_i x_i)$ with different affine factors in each coordinate, so that $u$ has no symmetry and vanishes to second order on the boundary, with $x$ measured from a point that is not the centre ($19$, $21$, $23$ and $25$ exact checks for $n = 2, 3, 4, 5$, including $R \le T$).
The integrals are exact rational numbers.

\nolinkurl{independent_check.py} was written by another model from the written proofs alone, without the code or the Lean file, and shares no code with the first program.
It checks $34$ algebraic identities, five positive polynomials and comparison reductions for every $n \ge 2$, the integral identities and forms on polynomials on a box with unequal sides for $n = 2, 3, 4$ ($30$, $32$ and $34$ exact checks), and every number of Table~\ref{tab:main} except the columns ``ball'' together with the column $Y$ of Table~\ref{tab:bestY}.
It reads the expected values from the README of the experiment, so it runs only in the repository layout (Section~\ref{sec:repro}).

These checks on explicit functions do not prove the identities; they test the proofs of Section~\ref{sec:ibp} against computation, including the signs and the factors $n$.

\paragraph{Negative control.}
Replacing the factor $(1 - x_i^2)^2$ by $1 - x_i^2$ gives a function of $H^2 \cap H^1_0$ of the cube whose normal derivative does not vanish.
For this function, in each dimension $n = 2, 3, 4, 5$, exactly seven of the exact checks fail: (I3), (T2), (T3), and both forms at the two test points other than $(1, 0, 0)$; all others, among them (I1), (I2), (I4), (T1), (T4) and (T5), still hold.
This is consistent with Remark~\ref{rem:hinged}: for this function, the checks that fail are (I3) and the statements derived from it.

\section{Floating-point context (not part of the proof)}
\label{sec:float}

\emph{All numbers in this section are floating-point values. They are not proved statements, and the proofs of Theorems~\ref{thm:buckling}--\ref{thm:compare} do not use them.}

\paragraph{A larger relaxation.}
The program \nolinkurl{level_one_relaxation.py} of the repository solves a semidefinite program with many more constraints than the proofs use: all integration by parts identities among the integrals $\int x^\alpha\,\partial^\beta u\,\partial^\gamma u$ with $|\alpha| \le 2$ and derivatives of order at most $2$, the equation tested with $Pu$ for every monomial $P$ of degree at most $2$, the normalization, and the positivity of the Gram matrix of all functions $x^\alpha\,\partial^\beta u$ with $|\alpha| \le 1$.
Its value is the largest value that these constraints allow for the quotient of step~2, divided by $\lambda_1$ (the sum over $i$ of the numerators of the Rayleigh quotients of $x_i u$, over the sum of their denominators).
Table~\ref{tab:sdp} compares it with the proved bounds.
For this manuscript the program was run again with the interior-point solver Clarabel~\cite{clarabel2024}; the values agree with those recorded in the repository to all nine printed decimals.
The solver reports ``Solved'' for the buckling problem and for the plate in the plane, and ``AlmostSolved'' for the plate in dimensions $3$, $4$ and $5$.
In these runs the many constraints that the proofs do not use did not lower the value by more than $6\cdot 10^{-8}$.
This says nothing about weights of higher degree or about other trial functions.

\begin{table}[t]
\centering
\small
\caption{Floating-point value of the larger relaxation (one run each), and the proved bounds. The last column uses the largest $Y$ with nine decimals that is admissible, so it is slightly below the corresponding column of Table~\ref{tab:main}, which uses six decimals. Not part of the proof.}
\label{tab:sdp}
\begin{tabular}{@{}rllll@{}}
\toprule
$n$ & buckling, relaxation & Theorem~\ref{thm:buckling} & plate, relaxation & Theorem~\ref{thm:plate}(a), $Y$ with nine decimals \\
\midrule
2 & 2.125000000 & 2.125000000 & 5.640116937 & 5.640116938 \\
3 & 1.872878160 & 1.872878160 & 3.987620442 & 3.987620499 \\
4 & 1.714531180 & 1.714531180 & 3.193044053 & 3.193044081 \\
5 & 1.605307871 & 1.605307869 & 2.728948114 & 2.728948124 \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Sampling the algebraic half.}
\nolinkurl{independent_check.py} also draws, for each problem and each $n \in \{2, 3, 5\}$, $20{,}000$ seeded sets of real numbers that satisfy the hypotheses of step~5, and none exceeds the bounds.
A floating-point search over such numbers reaches $2.1250000000$, $1.8728781598$, $1.6053078691$ for the buckling problem and $5.6401169380$, $3.9876204981$, $2.7289481238$ for the plate, in agreement with Theorem~\ref{thm:buckling} and with the last column of Table~\ref{tab:sdp}.
So step~5 appears to lose nothing in these dimensions; this is not a proof of that.

\paragraph{The ball.}
The program \nolinkurl{ball_check.py} computes the integrals of the proofs for the first eigenfunction of the unit ball of $\R^n$ from Bessel functions.
The equation of step~3 holds with a relative error below $10^{-12}$, and for $2 \le n \le 10$
\[
\text{ratio of the ball} \;\le\; \frac{\sum_i \cA(x_iu, x_iu)}{\lambda_1\sum_i\cB(x_iu, x_iu)} \;\le\; \text{bound}.
\]
For $n = 3$ the three numbers are $1.645184$, $1.661063$, $1.872878$ for the buckling problem and $3.238937$, $3.281560$, $3.987621$ for the plate (the script rounds to the nearest value).
Our value for the disk, $1.796395$, agrees with the value $1.796$ of~\cite{ashbaugh1999}, and the plate values $4.331076$ and $3.238937$ agree with $4.3311$ and $3.2390$ there~\cite[(3.69)]{ashbaugh1999}.

\paragraph{The plane.}
For $n = 2$ the bounds $1.982$ and $5.002$ of the companion manuscript~\cite{tanaka2026planar} are stronger than $2.125$ and $5.640119$.
They use the additional trial function $(x_1^2 + x_2^2 - \kappa)u$, whose overlap $\kappa$ with $u$ is unknown, and exact rational certificates on cells of $\kappa$.
We did not try such trial functions in higher dimensions.
We do not know how far the bounds of this paper are from the best constants.

\section{Prior work and comparison}
\label{sec:prior}

\subsection{The bounds that this paper improves}

Ashbaugh's survey~\cite[(3.61)--(3.64)]{ashbaugh1999} collects for the buckling problem the bound $\Lambda_2/\Lambda_1 < 1 + 4/n$ of Payne, P\'olya and Weinberger~\cite{payne1956} ($< 3$ in the plane) and the bound $\Lambda_2/\Lambda_1 \le (n^2 + 8n + 20)/(n+2)^2$ of Hile and Yeh~\cite{hileyeh1984} ($\le 2.5$ in the plane), and gives $1.796$ for the disk.
For the plate~\cite[(3.68), (3.69)]{ashbaugh1999} it gives $\Gamma_2/\Gamma_1 \le (1 + 4/n)^2$ from Payne, P\'olya and Weinberger and states that Hile and Yeh ``obtained the bounds $7.103$ and $4.792$ for dimensions $2$ and $3$ respectively'' and that in general these bounds are the unique root larger than $1$ of the cubic $(x - 1)^3 = 512x/(n^2(n+2))$; the values for the ball are $4.3311$ ($n = 2$) and $3.2390$ ($n = 3$).
The equation numbers refer to the PDF of the arXiv version \texttt{math/0008087v1}.

We read the statements of Hile and Yeh in a text extracted from the scanned paper and, for pages~124 and 126--129, in images of the pages.
Their Theorem~6 (p.~129) gives $(m^2 + 8m + 20)/(m+2)^2$ for the buckling problem on ``a bounded domain in $R^m$ with sufficiently smooth boundary'', and their abstract and introduction give $2.5$ for $m = 2$ and $2.12$ for $m = 3$.
Their Theorem~3 (p.~124) and the printed values on p.~128 are discussed in Section~\ref{sec:compare}.
We did not read their proofs, apart from the end of the proof of Theorem~3 (pp.~126--127).

\subsection{The counterexamples of Dai, Sun and Zhang}

In two preprints of November 2026~\cite{dai2026buckling,dai2026plate}, Dai, Sun and Zhang construct, in every dimension $d \ge 2$, smooth bounded connected domains whose ratio exceeds the value for the ball, first for $\Lambda_2/\Lambda_1$ and then for $\Gamma_2/\Gamma_1$.
The introduction of~\cite{dai2026buckling} says that the later inequalities of Cheng and Yang ``do not supersede the Hile--Yeh estimate'', and its Remark~6.1(i) states $C_d < S_d \le (d^2 + 8d + 20)/(d+2)^2$ and asks for the exact value of $S_d$; Corollary~\ref{cor:sup} gives the partial answer $S_d \le 1 + E_d$ for every $d \ge 2$.
The plate preprint~\cite{dai2026plate} contains no upper bound for the ratio.

\subsection{Universal inequalities for several eigenvalues}

Later work proves universal inequalities that involve several eigenvalues at once.
For the first ratio they give, as far as we have read (our arithmetic unless stated), weaker constants than Hile and Yeh.
McHale and Ufuktepe~\cite{mchale2001} prove for the plate $(\Gamma_2 + \cdots + \Gamma_{n+1})/\Gamma_1 \le n(1 + 24/n)$, $\sum_{i=1}^n\sqrt{\Gamma_{i+1}} \le (n + 4)\sqrt{\Gamma_1}$, and the gap inequality $\Gamma_{k+1} - \Gamma_k \le (8(n+2)/(n^2k^2))(\sum_{i=1}^k\sqrt{\Gamma_i})^2$; with $k = 1$ these give $(1 + 4/n)^2$ and $1 + 24/n$.
Ufuktepe and McHale~\cite{ufuktepe2002} prove $(\nu_2 + \cdots + \nu_{n+1})/\nu_1 < n + 4$ for the buckling problem, which gives $1 + 4/n$.
Both papers use the trial functions $x_i u$, made orthogonal to the first eigenfunction by a translation and a rotation; they bound sums over several eigenvalues, and we found in them no use of inequalities of the type~\eqref{eq:gramB}, \eqref{eq:gramS}, \eqref{eq:gramV}.
Jost, Li-Jost, Wang and Xia~\cite[Theorem~4.2 of the arXiv version]{jost2011} prove $\sum_{i=1}^n\Lambda_{i+1} + 4(\Lambda_2 - \Lambda_1)/(n + 4) \le (n+4)\Lambda_1$, which with $\Lambda_{i+1} \ge \Lambda_2$ gives exactly the constant of Hile and Yeh.

A helper model read the following for us, and the arithmetic for the first ratio is the helper's: Cheng, Huang and Wei~\cite{chenghuangwei} ($(1 + 4/n)^2$ and $1 + 24/n$ for the plate, from inequalities they quote); Ilias and Makhoul~\cite{iliasmakhoul} (for $k = 1$ the inequalities they quote give $(1 + 4/n)^2$); Cheng and Yang~\cite{chengyang2012} ($1 + 4(n + 4/3)/n^2$ for the buckling problem); Cheng, Qi, Wang and Xia~\cite{chengqiwangxia} (the same constant); Jost, Li-Jost, Wang and Xia on the buckling problem of order $l$~\cite{jost2010buckling} ($1 + 4(n+2)/n^2$ for $l = 2$); Araujo Filho, Miranda and Silva~\cite{araujo2026} (no new bound on either ratio); and the review of Ashbaugh~\cite{ashbaugh2004} (zbMATH 1062.35050), from which citing papers quote $\sum_{i=1}^n\Lambda_{i+1} \le (n+4)\Lambda_1$, giving $1 + 4/n$.

\subsection{What was searched, and what was not read}

We searched the arXiv (2024--2026, seven queries on buckling, clamped plate, biharmonic and Payne--P\'olya--Weinberger inequalities, about $30$ papers), the works citing Hile and Yeh in OpenAlex since 2016 ($33$ titles), the works citing~\cite{dai2026buckling} in Semantic Scholar, all $2377$ works on Hexagon, and the web for the constants $17/8$, $2.125$ and $\sqrt{n(n+2)}$ together with the buckling problem; several of these searches were made by a helper model.
We found no published bound on $\Lambda_2/\Lambda_1$ or $\Gamma_2/\Gamma_1$ below those of Hile and Yeh, and no statement of the bounds of this paper.

We did not read the full texts of: Ashbaugh~\cite{ashbaugh2004} (known through its review and the inequality others quote from it); Cheng, Ichikawa and Mametsuka~\cite{chengichikawa2009,chengichikawa2010} (known through quoted inequalities); Sun~\cite{sun2013}; Jin, Pu, Wei and He~\cite{jin2024} (abstract only; it states no constant for $\Gamma_2/\Gamma_1$); He and Jin~\cite{hejin2025} (abstract only; no constant for $\Lambda_2/\Lambda_1$); the papers of Cheng and Yang~\cite{chengyang2006buckling,chengyang2006plate} and of Wang and Xia~\cite{wangxia2011}; and the proofs of Hile and Yeh.
A bound in one of these papers below the bounds of Hile and Yeh would change the comparisons of Theorem~\ref{thm:compare} and Table~\ref{tab:main}, but not Theorems~\ref{thm:buckling} and~\ref{thm:plate}.
A search cannot show that no such bound exists.
For the buckling problem, the preprint~\cite{dai2026buckling} of November 2026 gives the bound of Hile and Yeh as the known upper bound of $S_d$; for the plate we know no statement later than Ashbaugh's survey of 2000 that the bound of Hile and Yeh is the best published one.

\section{Verification and reproducibility}
\label{sec:repro}

\subsection{Ancillary files and repository}

The ancillary directory \texttt{anc/} of this submission contains the five Python programs of the exact check, all at the top level (Table~\ref{tab:anc}); they use only the Python standard library.
The same files, the Lean file, the second check \nolinkurl{independent_check.py}, the floating-point programs of Section~\ref{sec:float}, the tests and the notes on prior work are in the public repository
\begin{center}
\url{https://github.com/tomato414941/truth-mines}
\end{center}
in the directories
\begin{center}
\nolinkurl{experiments/buckling-plate-ratio-all-dimensions} \quad and \quad \nolinkurl{TruthMines/BucklingPlateRatio}
\end{center}
at commit
\begin{center}
\texttt{a1f6550285954073dd2423c8983ffd53067db2bf}.
\end{center}
The Lean file and the Markdown notes are not in \texttt{anc/}, because the ancillary directory of the submission accepts only certain data and script formats; \nolinkurl{independent_check.py} is not in \texttt{anc/} because it reads its expected values from the Markdown README.
Table~\ref{tab:repo} lists these repository files with their digests.

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\caption{Ancillary files, their sizes in bytes and their SHA-256 digests at the pinned commit.}
\label{tab:anc}
\begin{tabular}{@{}lrl@{}}
\toprule
File & Bytes & SHA-256 \\
\midrule
\nolinkurl{anc/verify_bounds.py} & $8{,}600$ & \texttt{c691348f100ad1b9e1fc7087f87c91eaf977b833ac510905dccecaab94d156d7} \\
\nolinkurl{anc/ratio_bounds.py} & $4{,}617$ & \texttt{c8270f106440431c037e72b7e0473dd2be781592a621d4fbf3bc7226017b9a57} \\
\nolinkurl{anc/integral_identities.py} & $4{,}441$ & \texttt{bfd86dddea1ffd5357ac0911faf9f53ac9ca85e97eb9dbb3eac7531618a9fdc6} \\
\nolinkurl{anc/product_functions.py} & $3{,}414$ & \texttt{4c437fd40007d129aae505dbaf5ea57e51270e16d74f6d9e624c838f8be43a34} \\
\nolinkurl{anc/polynomials.py} & $3{,}388$ & \texttt{8b21f92dfc976e7db787e8dba92ea0df71442e78df5e50791d88414b011f171b} \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\caption{Repository-only files used in this paper, their sizes in bytes and their SHA-256 digests at the pinned commit. The first two are under \nolinkurl{TruthMines/BucklingPlateRatio/}, the others under \nolinkurl{experiments/buckling-plate-ratio-all-dimensions/}.}
\label{tab:repo}
\begin{tabular}{@{}lrl@{}}
\toprule
File & Bytes & SHA-256 \\
\midrule
\nolinkurl{AllDimensions.lean} & $28{,}542$ & \texttt{eddde22b6dcf3badf6743bcd2aeaa4d203a0872c71d8de0ee76c3205fb880f14} \\
\nolinkurl{README.md} (Lean) & $2{,}607$ & \texttt{5e707ecad097c2da3ec152315e7e62dab54bf400bbc00302ea375f5346338a64} \\
\nolinkurl{independent_check.py} & $22{,}077$ & \texttt{edf7f87154df86e871fd6be20858e8661ecafc9dc04d3a58ef1ebf700f8299a2} \\
\nolinkurl{README.md} (experiment) & $27{,}993$ & \texttt{5badc19de4cec20c17a25b0e62f88e75d1ab4c0f771ba311a5fe7f074be6aa28} \\
\nolinkurl{literature-notes.md} & $11{,}225$ & \texttt{661f718a4279d42288efc0eb2c3aa5614e7928b8603322be35001d21fb41b941} \\
\nolinkurl{prior-work.md} & $16{,}929$ & \texttt{9e24da002a50a010e190566b9349f7dea6b5081f46fb91270cac81552a593b3c} \\
\nolinkurl{level_one_relaxation.py} & $8{,}511$ & \texttt{909983a3370662b75bf2e88dd2371dcbdd9e5a3e659d9882745fa0355aaa537f} \\
\nolinkurl{ball_check.py} & $3{,}823$ & \texttt{2639850defa6341694af75a95cbbf32cea9ad58c2781f6da500dfc22c10b0530} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Commands}

From the root of the unpacked submission run
{\small
\begin{verbatim}
python3 -B -O anc/verify_bounds.py
\end{verbatim}
}
\noindent It prints
{\small
\begin{verbatim}
algebra: 15 polynomial identities checked
all dimensions: 4 facts checked for every n >= 2
dimension 2: 19 integral identities checked on an explicit function
dimension 3: 21 integral identities checked on an explicit function
dimension 4: 23 integral identities checked on an explicit function
dimension 5: 25 integral identities checked on an explicit function
\end{verbatim}
}
\noindent followed by the rows of Tables~\ref{tab:main} and~\ref{tab:bestY} (without the columns ``ball'' and $Y_n$) and the line \texttt{every check holds; each bound is rounded up to six decimals, and best Y is exact}, and exits with status~$0$; on any failure it prints the failed checks and exits with status~$1$.
No check is an \texttt{assert} statement, so \texttt{-O} disables none of them, and \texttt{-B} keeps Python from writing \texttt{\_\_pycache\_\_} into \texttt{anc/}.
It takes a few seconds on one core.
In the repository, at the pinned commit, the second check is \texttt{python3 independent\_check.py} in the experiment directory, and the Lean file is built from the repository root with \texttt{lake build} \nolinkurl{TruthMines.BucklingPlateRatio.AllDimensions}.

For this manuscript we ran, from a fresh copy of the pinned commit on a machine separate from the one where the files were written (Python~3.12.3): \nolinkurl{verify_bounds.py} in the layout of \texttt{anc/} (output as above, exit status~$0$, no \texttt{\_\_pycache\_\_} written); \nolinkurl{independent_check.py} in the repository layout (``All independent checks passed.''); the negative control of Section~\ref{sec:python}; \nolinkurl{ball_check.py} and \nolinkurl{level_one_relaxation.py} (Section~\ref{sec:float}); the $32$ tests of the experiment directory, which all passed (pytest~9.2.0, NumPy~2.5.5, SciPy~1.18.1, Clarabel~0.11.1); the Lean build and audit of Section~\ref{sec:lean}; and a separate script, written for this manuscript and using computer algebra, that rechecks every identity displayed in Sections~\ref{sec:ibp}--\ref{sec:compare}, every number of Tables~\ref{tab:main} and~\ref{tab:bestY}, the differences after Lemma~\ref{lem:rational}, the printed values of Hile and Yeh, and the expansions of Theorem~\ref{thm:compare}(c).

\subsection{Trust boundary}

\begin{enumerate}
\item \emph{Analytic half.} Sections~\ref{sec:setting} and~\ref{sec:ibp} and steps~1--4 of Sections~\ref{sec:proof-buckling} and~\ref{sec:proof-plate} are proved by hand in this paper, apart from standard facts cited in the proofs (the Riesz representation theorem, the Rellich--Kondrachov theorem on a ball, and the spectral theorem for compact self-adjoint operators). No published eigenvalue inequality is used. This half is not formalized; the identities are tested on explicit functions in exact arithmetic.
\item \emph{Algebraic half.} Step~5 of both proofs, Lemmas~\ref{lem:cubic} and~\ref{lem:rational}, Theorem~\ref{thm:compare}(a), the comparison in Theorem~\ref{thm:compare}(b) and the values for $n = 2, 3$ are proved by hand and formalized in Lean~4 (Section~\ref{sec:lean}).
\item \emph{Per-dimension constants.} The admissible numbers of Table~\ref{tab:bestY} rest on exact rational evaluations of~\eqref{eq:test} by two programs; the general statement of Theorem~\ref{thm:plate}(a) is formalized.
\item \emph{Not needed.} The floating-point computations of Section~\ref{sec:float} and the tests of the repository are not part of the proofs.
\item \emph{Review.} No independent human peer review has been performed yet.
\end{enumerate}

\subsection{AI assistance disclosure}
\label{sec:ai}

We record the role of AI tools in this work.
The human contributor directed the research program, approved the release scope, and takes responsibility for the submission.
An agent running Claude Fable~5.2 found the proofs, wrote the proof notes on which Sections~\ref{sec:setting}--\ref{sec:compare} are based, the Lean formalization, the programs \nolinkurl{verify_bounds.py}, \nolinkurl{ratio_bounds.py}, \nolinkurl{integral_identities.py}, \nolinkurl{product_functions.py}, \nolinkurl{polynomials.py}, \nolinkurl{ball_check.py} and \nolinkurl{level_one_relaxation.py}, and the literature notes; a helper agent running a Claude Sonnet model read several of the papers of Section~\ref{sec:prior} and made several of the searches.
A reviewing agent running \texttt{gpt-6.2-sol} (reasoning effort high) received the written proofs alone, refereed the setting, the six lemmas and the three proofs, and wrote \nolinkurl{independent_check.py}; its report found no gap and confirmed that the proofs use no regularity of the boundary, no connectedness, no sign of $u$ and no simplicity of $\lambda_1$.
Gemini~4 Neon (medium effort) read the proofs, the Lean file, the notes and the programs, ran nothing, and found no gap; it also reported that the hypotheses of the main Lean theorems equal the relations of steps~1--4 coefficient by coefficient.
After changes requested in these reviews (among them the derivation of Proposition~\ref{prop:hileyeh} and the per-dimension constants), Gemini~4 Neon read the changes together with images of pages~124 and 127--129 of~\cite{hileyeh1984} and reported that each change and the derivation are correct; the reviewing GPT agent did not review the changes, and a separate GPT run that reviewed the record of the work ran both checks after the changes, and both passed.
Claude Opus~5.5 drafted this manuscript and its bibliography; re-ran both checks, the negative control, the floating-point programs, the Lean build and the axiom audit from the pinned commit; wrote and ran the computer-algebra check of all displayed identities and table entries described above; and checked the bibliographic data of the references against Crossref, arXiv and publisher pages with the help of a subagent of the same model.
An independent read-only cross-vendor audit of this manuscript, its bibliography and the submission sheet was carried out with \texttt{gpt-6.1-terra} (Codex CLI, medium reasoning effort), which re-ran \nolinkurl{verify_bounds.py} and \nolinkurl{independent_check.py} under \texttt{python3 -B -O}, verified all 20 file sizes and SHA-256 digests, checked pure ASCII and all 31 BibTeX citations, confirmed the variational setup, the Hile--Yeh Theorem~3 cubic derivation, the printed-table comparison (including $m = 8$), and the Lean theorem names and scope statement (without re-running the Lean build, LaTeX build, ZIP recipe, floating-point programs, full bibliography check or live OpenAPI fetch); its packaging finding on the submission sheet (removing an optional \texttt{formal-artifact} upload note) was applied before final compilation.
An orchestrating agent running Gemini~4 Neon independently rebuilt and audited the Lean file, coordinated merge, audit integration, compilation, visual inspection and archive packaging.
No independent human peer review has been performed yet.

{\small
\bibliographystyle{plain}
\bibliography{references}
}

\end{document}